%% file: main.tex
\PassOptionsToPackage{hypertexnames=false}{hyperref}
\documentclass[a4paper,12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two temperature reversals in local response under reversible thermal dynamics},pdfauthor={Rongzhen Dai}}
\usepackage{array,booktabs,float}
\begin{document}
\begin{center}
{\LARGE\bfseries Two temperature reversals in local response under reversible thermal dynamics\par}
\medskip
{\large Rongzhen Dai\par}
Independent Researcher, Yangzhou, Jiangsu, China\\
\href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}
\end{center}
\begin{abstract}\normalsize
A particle can reach a target along two routes. We add the same positive proposal rate in both directions to the first edge of either route. Which choice gives the higher probability of occupying the target at a prescribed time? Metropolis always accepts level and downhill jumps. Barker accepts level jumps half the time and downhill jumps more often. On a fixed family of four-hop energy landscapes, at each sufficiently short positive observation time, the preferred entrance under Barker switches exactly twice over the entire positive inverse-temperature range. Each run is held at its chosen temperature. Metropolis favors the right entrance throughout. At high temperature, the leading shortest-path term for the left-minus-right Barker contrast is quadratic in inverse temperature. The next time order contains a linear term of opposite sign, which produces the first switch. With unknown kinetic prefactors on an eight-state member of this family, identical equilibrium populations and state-by-state holding-time laws permit opposite decisions at $t=1$, yet every compatible process favors the right entrance at $t=4$. Knowing the probability that a departure from a specified well goes to a specified neighbor resolves the ambiguity. For two such processes, record a one if the first jump from the fork goes to a specified neighbor by time $t$, and zero otherwise. Distinguishing their preferred entrances with fixed accuracy takes order $t^{-1}$ of these trials or order $t^{-4}$ with only target occupation at $t$. For these two models we prove that in 6,000 unit-time trials the first indicator gives less than $4.2\%$ error under either process, while every target-only strategy has equal-prior error above $40\%$. On a three-by-three charge-conserving lattice, changing the acceptance rule can likewise reverse which source gives the larger circulation, at fixed preparation and matched mean counts of accepted equilibrium jumps.
\end{abstract}

\begin{figure}[!htb]\centering
\includegraphics[width=\linewidth]{temperature.pdf}
\caption{Two reversals at unit observation time on one fixed landscape. At each inverse temperature $\beta$, let $P_L$ and $P_R$ be the target occupation probabilities at $t=1$ when rate $\rho=1$ is added in both directions at the left or right entrance, respectively. The fixed site energies are $(0,0,2x,x,0)$ and $(0,0,y,0,0)$ with $x=\log 3$ and $y=\log 8$. The solid Barker curve is $100(P_L-P_R)/(P_L+P_R)$, positive when the left entrance wins. The dashed curve uses the leading fourth-order terms. (a) At high temperature the next time order reverses the sign given by the shortest paths. (b) The second switch precedes the dashed curve's crossing. The two certified sign changes show at least two reversals at $t=1$; the exact count of two over all $\beta>0$ holds for sufficiently small positive $t$.}\label{fig:cooling}
\end{figure}

\section{Introduction}
Consider a particle released at a fork. Two routes lead to the same target, and we can increase the rate of proposed jumps at either entrance by the same amount. Which entrance enhancement gives a higher probability of finding the particle at the target at a specified time? We call the location of this local rate increase the source. Figure~\ref{fig:cooling} compares the two entrances across temperatures for one fixed energy landscape. Figure~\ref{fig:energy} shows the routes and a short-time comparison between acceptance rules at fixed temperature, with the same starting state, equilibrium distribution, and proposals for each placement.

A temperature change can reverse this choice twice on the same landscape. A second difficulty arises at a single temperature. An observer may know how often the particle occupies each well and how long it stays there, yet be unable to decide which entrance to accelerate. In our example a measurement of the direction of departure at one well settles the early choice. At a later observation time, the same population and holding-time measurements suffice on this ring. We identify the entire set of kinetics consistent with the measurements and compare the time required to decide where to intervene.

Counting transitions between wells is an experimentally accessible starting point. Wu et al.\ measured how often a trapped bead stayed in the same well or switched wells between successive samples \cite{Wu2009}. With two wells, an exit fixes the destination. At a fork it leaves a choice. Dixit and Dill used maximum caliber to infer Markov transition probabilities from stationary populations and a global kinetic average \cite{Dixit2014}. Zheng and Lu showed that hidden-state memory can change directional count responses even when a Markov surrogate reproduces the occupations and single-state holding-time distributions \cite{ZhengLu2026}. Here we allow every reversible chain on a prescribed ring consistent with a separate escape rate at each site. We ask when all those chains give the same intervention and which additional count separates them when they disagree.

We test a different implication on a charge-conserving lattice. Here we change the acceptance rule at fixed temperature and ask if the preferred source changes. In this system the probe measures the sum of the oriented electric fields around one elementary square and the perturbation increases the proposal rate for a local circulation update. We prepare the field in two different ways, by releasing an applied field or adding a loop according to the initial circulation. The response contrasts for the two pure preparations under both rules give an exact criterion for the mixtures that reverse the ranking. Deterministic bounds establish reversal on the three-by-three lattice, including with matched equilibrium accepted-jump counts; independent-batch simulations resolve reversal on the four-by-four lattice.

Metropolis and Barker acceptance weight energy-changing jumps differently while preserving the same Gibbs distribution for symmetric proposals \cite{Metropolis1953,Barker1965}. The logistic energy dependence also occurs in the nearest-neighbor Ising spin-flip dynamics of Glauber \cite{Glauber1963}. Peskun compared the asymptotic variances of equilibrium averages for reversible chains with a common proposal \cite{Peskun}. Studies of kinetically constrained systems show how permitted moves affect relaxation even at fixed equilibrium \cite{Ritort,Garrahan}. Conventional Mpemba comparisons vary the preparation under a common final dynamics \cite{Lu,Klich}; they include colloidal experiments \cite{Kumar} and many-body linear response \cite{Ben}. The review by Teza et al. compares Metropolis and Glauber rates in random energy models and discusses the roles of higher moments and boundary coupling \cite{Teza}. Changing proposals at fixed equilibrium can also change slow relaxation modes \cite{Klich2026}. These results establish the importance of the kinetic rule; our question concerns the relative responses to two local rate changes from the same initial ensemble, rather than sampling efficiency or overall relaxation speed.

Li et al. found two successive exchanges of pathway dominance as the first-passage time varies in an irreversible network of unequal route lengths \cite{Li2014}. Fitzgerald et al. showed that the time available for a Brownian transition can change the preferred pathway \cite{Fitzgerald2023}; Ahmad et al. also found a change in the overall preferred route as temperature varied \cite{Ahmad}. Wang and Lu considered the control of global relaxation by varying barriers during the evolution \cite{WangLu2026}. We compare two static entrance-rate enhancements at a given temperature and measure target occupation at a specified observation time. The two acceptance rules preserve the same equilibrium distribution. For equally long routes, the shortest-path rate product is known from early-time first-passage and graph heat-kernel theory \cite{Lawley,Steinerberger}. We derive the next coefficient of the difference between the two intervention responses. For a fixed family of four-hop energy landscapes this yields exactly two temperature crossings at every sufficiently short positive observation time. Figure~\ref{fig:energy} gives an example of opposite short-time rankings; the finite-time calculation resolves both crossings.

For the lattice model, local electric-field algorithms preserve the net outgoing field at each vertex (Gauss charge) \cite{Maggs}, and additional conservation laws can restrict transport \cite{Gromov,Khemani,Sala}. Local symmetry-breaking impurities can affect spatially resolved relaxation \cite{Li}. Our oriented loop updates draw on models with exponential symmetry \cite{Hu,HuHan} and their gauged counterparts \cite{Delfino}. The lattice comparison uses the mean circulation around the same elementary square as its probe. Here the two preparations yield opposite rankings under Metropolis acceptance even though their edge means agree; each mixture is then held fixed while the acceptance rule is changed. Section~\ref{sec:network} gives the two-route theorem and then asks how to choose an entrance using passive observations. Sections~3--6 establish the lattice reversal and identify the competing local updates. Section~7 derives the energy-dependent sign criterion and connects it to the lattice.

\section{Two temperature reversals on a fixed energy landscape}\label{sec:network}
Consider two paths of $n\ge4$ edges from a common start $S$ to a common probe $T$. The particle starts at $S$, and the measured quantity is the probability of occupying $T$ at observation time $t$. For a proposed jump with energy change $\Delta E$ at inverse temperature $\beta$, Metropolis accepts with probability $\min\{1,e^{-\beta\Delta E}\}$ and Barker with probability $(1+e^{\beta\Delta E})^{-1}$. For acceptance rule $r$, let $D_r(t)$ be the target occupation probability with the left entrance enhanced minus that with the right entrance enhanced. All edges have unit symmetric proposal rate. A source adds the same rate $\rho>0$ in both directions at the entrance of either the left or the right route. The five successive values of $e^{\beta E}$ for $n=4$ are $(1,1,a^2,a,1)$ on the left and $(1,1,b,1,1)$ on the right, with $a,b>1$ [Fig.~\ref{fig:energy}(a)]. The zero-energy entrance step gives both enhanced edges identical equilibrium conductance, allowing a common accepted-jump clock for the two layouts within each rule. For longer routes, insert $n-4$ additional zero-energy sites after each entrance. Detailed balance fixes the same Gibbs law for both source placements and rules.

\begin{figure}[!htb]\centering
\includegraphics[width=0.90\textwidth]{energy_paths.pdf}
\caption{Where switching the acceptance rule reverses the preferred source. The parameters $a,b>1$ set the left and right barrier heights in thermal units ($2\log a$ and $\log b$). (a) Four-hop routes at $a=3$, $b=8$, with dimensionless site energies $\beta E$. The left descent takes two steps and the right descent takes one. (b) In the shaded region, speeding the right entrance gives greater short-time target occupation under Metropolis, while speeding the left gives greater occupation under Barker. Each curve marks equality of the leading short-time coefficients for one rule. The dot marks the example in (a).}\label{fig:energy}
\end{figure}

At order $t^n$, reaching $T$ requires a shortest path. Its weight is a product of jump rates, as in the short-time expansion for first arrival \cite{Lawley}. Occupancy has the same leading coefficient because arriving and then leaving takes an additional jump. Apart from a common positive factor, the left and right products are $a^{-2}$ and $b^{-1}$ for Metropolis, and $a^2/[(1+a^2)(1+a)^2]$ and $b/[2(1+b)^2]$ for Barker. Hence Metropolis favors the right source and Barker the left at early times throughout the open region
\begin{equation}
  1<b<a^2,\qquad
  \frac{b}{2(1+b)^2}<\frac{a^2}{(1+a^2)(1+a)^2}.
 \label{eq:barriers}
\end{equation}
For every $a>1$ there are such $b$: at $b=a^2$ the strict Barker inequality reduces to $2(1+a^2)>(1+a)^2$, and it persists for $b$ slightly smaller. Extra equal-energy hops multiply both products for a given rule by the same positive factor and leave this parameter region unchanged. Physically, Metropolis accepts each downhill step with probability one, while Barker distinguishes a descent split across two steps from a single descent followed by a level step.

For $a=3$ the region is $b_c(3)<b<9$, with $b_c(3)\simeq6.74053$. At $b=8$, $n=4$ and $\rho=1$, deterministic enclosures establish opposite rankings when both rules are observed at time $1$. The rankings are also opposite when the rules are compared at equal mean equilibrium accepted-jump counts, using Barker time $t_B=1$ and Metropolis time $t_M=(478/865)t_B$. At $t_B=4$, both rules favor the right source in the equal-time and matched-count comparisons (supplementary material, Sec.~10). The fixed-time response therefore extends the short-time barrier prediction and exhibits a transient reversal.

\paragraph{Temperature criterion on a fixed landscape.}
Keep the site energies fixed and vary the inverse temperature $\beta$. Consider two internally disjoint paths of the same length, with the unit symmetric base proposals and entrance enhancement just defined, and no other edges. For a route $\gamma$ let $d_i$ be its successive energy changes from $S$ to $T$, $\Delta=E_T-E_S$, $V_\gamma=\sum_i|d_i|$ and $S_\gamma=\sum_i d_i^2$. The order-$t^n$ source contrast is $\rho/n!$ times the difference of the two products of acceptance probabilities, left minus right. The products on each route are
\begin{align}
 \Pi_{M,\gamma}&=\exp[-\beta(\Delta+V_\gamma)/2],\notag\\
 \Pi_{B,\gamma}&=2^{-n}\exp[-\beta\Delta/2-C_\gamma(\beta)],
 & C_\gamma(\beta)&=\sum_i\log\cosh(\beta d_i/2).
 \label{eq:temperature}
\end{align}
Metropolis therefore favors the entrance with smaller $V_\gamma$ at sufficiently short times for each $\beta>0$. For Barker, the entrance on the route with smaller $C_\gamma$ gives the larger early response. At high temperature $C_\gamma=\beta^2 S_\gamma/8+O(\beta^4)$, whereas at low temperature $C_\gamma/\beta\to V_\gamma/2$. Thus if $V_L>V_R$ and $S_L<S_R$, Metropolis favors the right at every positive temperature in the short-time limit. Barker favors the left at sufficiently high temperatures and the right at sufficiently low temperatures. By continuity its leading contrast vanishes at least once between the two regimes. At high temperature with $S_L\ne S_R$, the magnitude of the leading Barker contrast coefficient scales as $\beta^2$. At each fixed positive $\beta$ away from a zero of the leading coefficient, this expansion fixes the sufficiently short-time ordering. Near $\beta=0$, the next time coefficient produces an additional crossing for the family derived below.

For the fixed-landscape example, let $E_0$ be the energy unit and interpret Fig.~\ref{fig:energy}(a) at the reference temperature $\beta E_0=1$. The following energies and inverse temperatures are expressed in units of $E_0$ and $E_0^{-1}$, respectively. Then $V_L=4\log 3>2\log 8=V_R$, while $S_L=6(\log 3)^2<2(\log 8)^2=S_R$. The unique positive zero of the leading Barker contrast lies near $\beta=5.85780521$. At observation time $t=1$ the full rate matrices also resolve opposite rule rankings at $\beta=1$ and a right preference for both rules at $\beta=6$. At $\beta=5$, however, Barker favors the left at $t=0.1$ and the right at $t=1$. At $t=1$, continuity therefore places a Barker zero between $\beta=1$ and $5$, below the bracketed short-time zero; at $\beta=5$ the ordering changes between the two specified observation times. The supplementary material gives the root bracket, the finite-time contrasts and their error bounds in the subsection on fixed-route temperature dependence.

\paragraph{The next time order and two reversals.}
The shortest-path product determines the coefficient of the lowest possible power of time. On an even cycle the next term comes from the time spent at vertices along a shortest route (see also the bipartite heat-kernel expansion \cite{Steinerberger}). Write $D_B(t)=c_n t^n+c_{n+1}t^{n+1}+\cdots$, and let $b_L,b_R$ denote the Barker acceptance probabilities for stepping back from the target to the last vertex on either route. For the two static entrance enhancements,
\begin{align}
 n!c_n&=\rho(\Pi_{B,L}-\Pi_{B,R}),\label{eq:nextlead}\\
 (n+1)!c_{n+1}&=-\rho\big[(n+1+\rho)(\Pi_{B,L}-\Pi_{B,R})\notag\\
 &\qquad+\Pi_{B,L} b_R-\Pi_{B,R} b_L\big].\label{eq:nexttime}
\end{align}
At equal products $\Pi_{B,L}=\Pi_{B,R}=\Pi$, the next coefficient has the sign of $b_L-b_R$. The sum of the two Barker acceptance probabilities on each edge is one. This identity expresses a difference in the time spent along the paths in terms of the two reverse rates at the target. Making the target absorbing leaves the coefficient at equal products unchanged (supplementary Sec.~11.1). In the high-temperature regime of the following family, the two coefficients favor opposite entrances.

For a family of fixed four-hop landscapes let the left and right energies, from start to target, be
\begin{equation}
 (0,0,2x,x,0),\qquad (0,0,y,0,0),\qquad x>0,\quad \sqrt{3}<y/x<2.
 \label{eq:family}
\end{equation}
At any fixed $\rho>0$ with the unit symmetric base rates specified above, there is a $t_0>0$ such that for every $0<t<t_0$ the Barker contrast has exactly two positive inverse-temperature zeros. As $\beta$ increases, the preferred entrance changes from right to left and back to right, whereas Metropolis favors the right entrance throughout. The first Barker zero is
\begin{equation}
 \beta_{\rm small}(t)=\frac{2x}{5(2y^2-6x^2)}t+O(t^2).
 \label{eq:smallroot}
\end{equation}
The second converges as $t\to0^+$ to the unique positive zero of the shortest-path coefficient. The full proof in Sec.~11 of the supplementary material controls both the high-temperature limit and the low-temperature tail. At high temperature the leading product difference is quadratic in $\beta$, but the next coefficient contains a term linear in $\beta$ with the opposite sign. For any sufficiently small fixed positive observation time the latter selects the right entrance at sufficiently high temperature. This explains why taking the short-time limit first at a fixed positive $\beta$ yields a different sign.

\paragraph{Two reversals at finite observation time.}
For $x=\log 3$, $y=\log 8$, $\rho=1$ and $t=1$, deterministic interval calculations certify $D_B<0$ at $\beta=0.1$, $D_B>0$ at $\beta=1$, and $D_B<0$ at $\beta=5$. The corresponding contrasts are approximately $-3.05309\times10^{-6}$, $2.46540\times10^{-5}$ and $-1.03461\times10^{-9}$, and Metropolis is negative at all three points. Two sign-changing brackets are $(0.345602634811,0.345602634812)$ and $(4.906656678563,4.906656678564)$. They establish at least two reversals at this prescribed observation time. At $t=1$ the high-temperature reversal and the location of the second bracket cannot be obtained from the shortest-path coefficient alone. Figure~\ref{fig:cooling} shows how the finite-time comparison departs from the shortest-path prediction. Section~11 of the supplementary material gives the numerical enclosures and the proof.

\subsection{Which measurements determine the better entrance?}\label{sec:calibration}

\paragraph{Passive calibration.}
Fix the example in Fig.~\ref{fig:energy} at $\beta=1$. We now allow an unknown symmetric proposal rate on each edge. This change in assumptions lets us ask what can be inferred without presupposing a particular set of barrier prefactors. Number the sites along the left path as $0,1,2,3,4$ and along the right as $0,7,6,5,4$, with $S=0$ and $T=4$. Before either intervention the measured quantities are the equilibrium populations $w_i/W$ and the exponential escape rates $\lambda_i$, where
\[
 (w_0,\ldots,w_7)=(1,1,1/9,1/3,1,1,1/8,1),\qquad W=\sum_i w_i .
\]
We retain these one-site summaries and discard the sequence of destinations. Take the escape rates to be those of the unit-proposal Barker example. Write $Q$ for the passive generator and $g_i=w_i Q_{i,i+1}$ for the conductance of edge $i$ in unnormalized weights, with indices modulo eight. Detailed balance gives $g_i=w_{i+1}Q_{i+1,i}$. Thus the data fix the adjacent sums
\[
 g_{i-1}+g_i=w_i\lambda_i=g^*_{i-1}+g^*_i,\qquad
 g^*_i=\frac{w_i w_{i+1}}{w_i+w_{i+1}} .
\]
Increasing one conductance forces an equal decrease in the next. Following the ring once gives every compatible chain,
\begin{equation}
 g_i=g_i^*+(-1)^i z,\qquad -1/12\le z\le 1/10 .
 \label{eq:passive}
\end{equation}
The bounds enforce nonnegative rates. At each endpoint one edge closes. In the interior, Barker proposals of rate $g_i/g_i^*$ realize the whole family at unchanged well energies.

\paragraph{Same added channel, different decisions.}
Open a parallel channel of rate $1/2$ in each direction on edge 0 or edge 7. Both entrances join equal-energy sites, so this adds one unit of symmetric proposal rate as before. Each intervention increases the equilibrium jump rate by $1/W$ for every $z$. The change is additive even when the original entrance rates differ. Let $\Delta(t,z)$ be the left-minus-right difference in target occupation. It equals $D_B(t)$ at $z=0$ for these fixed energies.

At $t=1$ the left entrance wins precisely for $z_-<z<z_+$, where $z_-\simeq-0.05834906$ and $z_+\simeq0.01551153$. The two choices tie at the boundaries. At $t=4$ the right entrance wins throughout Eq.~\eqref{eq:passive}, by more than $2\times10^{-4}$ in occupation probability (Fig.~\ref{fig:choices}). These are bounds over a continuum of rates. Section~12 of the supplementary material proves the signs and counts the roots. Thus the same passive measurements suffice for the later decision even though they leave the generator undetermined.

\begin{figure}[!htb]\centering
\includegraphics[width=\linewidth]{entrances.pdf}
\caption{Choosing an entrance with fixed populations and escape rates. Positive contrast favors the left. The shaded interval in (a) contains every left-favoring chain at $t=1$. In (b) all contrasts are negative. The circle and square mark $z=0$ and $1/30$, respectively, the two chains used in the trial comparison. The vertical scales differ.}\label{fig:choices}
\end{figure}

\paragraph{Where to count exits.}
At the left barrier, site 2, the probability of leaving towards site 3 is
\[
 p_2=\frac{g_2}{g_1+g_2}=\frac{5+60z}{11}.
\]
A single branching probability therefore fixes the early choice. For a record of 370 departures from site 2, count those going to 3. Choose left for counts 65 through 180, right for at most 37 or at least 219, and defer otherwise. With a count fixed in advance, the probability of giving a wrong direction is at most $5\%$ over the entire family, with deferrals included in the denominator. At $z=0$ this rule returns the correct direction with probability $0.90065$. Near a tie it usually defers.

Starting at $S$, one continuous record takes about 11,246 time units on average to collect these departures at $z=0$. The corresponding test at $S$ takes 60,808. Restarting at $S$ after each counted departure changes the comparison to 13,282 and 10,919, respectively, if resets are instantaneous. The barrier gives more information per departure, but the repeated trip to it can cost more than the saving in counts. Section~12 compares all eight sites under the same testing rule.

\paragraph{One bit per trial.}
Consider two possible calibrations, $z=0$ and $z=1/30$. At $t=1$ the former favors the left entrance and the latter the right. Release the particle at $S$ in each of 6,000 independent trials. With both entrances unmodified, record whether the first jump occurs by time one and goes to site 1. A count of at least 1,960 selects the right entrance, with smaller counts selecting the left. The two error probabilities are $4.01\%$ and $4.17\%$ to two decimals. The more frequent first jump to the left signals the case in which adding the channel on the \emph{right} helps more.

For the same number of starts and the same time per trial, recording only whether the particle occupies $T$ at time one gives an average error above $40\%$ for equal prior weights. This bound allows the observer to choose either enhancement or none before each trial using all previous bits. The comparison concerns two forced choices with no deferral. Both the preferred entrances and the separation in error persist under arbitrary fixed relative changes of up to $0.1\%$ in the passive conductances, with the first-jump errors then below $4.7\%$.

The difference has a geometric origin. In short trials the first jump carries a signal of order $t$, while occupation at a target four hops away occurs with probability of order $t^4$. Let the trial duration and the observation time for the intervention both shrink as $t$. For these two chains and any fixed error tolerance between zero and one half, the required numbers of trials scale as $\Theta(t^{-1})$ and $\Theta(t^{-4})$, respectively. The first-jump scaling is optimal even with the full trajectory. The proof in supplementary Sec.~12 gives the corresponding distance dependence on a finite graph.

\begin{figure}[tbp]\centering
\includegraphics[width=\textwidth]{matched_mean.pdf}
\caption{Matched means and opposite spatial responses. (a) The common source column, the two alternative local source sites, the probe, and the oriented composite move (the drawn patch is schematic). (b,c) Metropolis contrasts for the field-release and conditional-loop preparations at $\beta U=1$. Open symbols: $\rho=1/4$, $u=0.5$; filled symbols: $\rho=4$ with the same expected number of proposed updates as the open symbols at each $L$. Each midpoint estimate pairs two independent half-time paths from one equilibrium start (supplementary material, Sec.~3). The nominal simultaneous 95\% intervals include numerical bias and normalization bounds (supplementary material).}
\label{fig:main}
\end{figure}

\section{Lattice dynamics and the local response}
The two-route model ranks two local changes to the jump dynamics by their response at a fixed time. Here the two choices are the sites of an extra source on a charge-conserving lattice. The readout is the mean circulation around one square. Both source layouts preserve the same Gibbs law. We compare how the initial preparation and the acceptance rule affect the ranking.

Let $E_e\in\mathbb Z$ be the flux on oriented edges of an $L\times L$ square torus, in the sector with zero Gauss charge at each vertex and zero net flux across each of the two periodic cuts. The field is $E=C^Th$, where $C$ is the face-by-edge boundary matrix and $h$ is an integer plaquette height, defined up to a common shift. A plaquette is one elementary square of the lattice. With $v_{x,y}$ its oriented boundary at $(x,y)$, choose $v=v_{0,0}$ and define
\begin{equation}
 H_E=\tfrac{U}{2}\sum_e E_e^2,\qquad s(E)=E\cdot v,\quad \|v\|^2=4.
 \label{eq:model}
\end{equation}
Ordinary moves add or subtract $v_{x,y}$. The right-oriented composite moves add or subtract $w_{x,y}=2v_{x,y}-v_{x+1,y}$. They conserve the row label $\sum_x 2^x h_{x,y}$ modulo $2^L-1$, whereas ordinary loops can break this additional constraint. Both conserve all vertex charges and winding. In the baseline continuous-time Metropolis dynamics, each proposed loop and its inverse have equal attempt rates and acceptance $\min(1,e^{-\beta\Delta H_E})$. Thus a spatially oriented proposal rule is compatible with detailed balance.

In the two layouts, ordinary proposals occur along the common column $(0,y)$ at rate $\gamma$, with one extra ordinary source at either $(-1,0)$ or $(1,0)$ at rate $\rho\gamma$. Composite proposals occur at all plaquettes with rate $\gamma$; rates are per sign. The ordinary column connects the sectors labeled by the modular row invariants, making the dynamics irreducible, and each layout has the Gibbs law $\pi(E)\propto e^{-\beta H_E}$. We set $\beta U=1$ and measure scaled time as $u=\gamma t$. Let $Q_-$ and $Q_+$ be the dimensionless left and right generators. For a density $f$ relative to $\pi$, the contrast in the plaquette circulation is
\begin{equation}
 D_f(u)=\langle f,(e^{uQ_-}-e^{uQ_+})s\rangle_\pi .
 \label{eq:contrast}
\end{equation}
Positive $D_f$ means the left source leaves the larger mean circulation.

\subsection{Second moments of the proposed moves}
For the right-oriented composite moves the unweighted second proposal moment, omitting a common rate factor for the two signs, is
\begin{align}
 M_2&=\sum_{i}w_i w_i^T=5\sum_i v_i v_i^T\notag\\
 &\quad-2\sum_i(v_i v_{i+\hat x}^T+v_{i+\hat x}v_i^T).
 \label{eq:proposal}
\end{align}
Periodic summation makes $M_2$ identical for the reflected composite rule. The fourth proposal moments differ in the following example: choose an edge test vector $z$ whose plaquette contractions $v_i\cdot z$ are $(1,2,-3,0,\ldots)$ on one row and zero elsewhere ($L\ge4$). Such a vector exists because these contractions sum to zero. The right and left sums of $(w_i\cdot z)^4$ are 3698 and 4274, although both second sums are 86. A description based only on this proposal tensor loses the orientation dependence of the accepted jumps.

\section{Matched mean fields and the conditional response}
First equilibrate in the tilted dimensionless energy $H_E/U-s/2$, then remove the field. The resulting density is $f_h=e^{s/2}/Z$, where $Z=\langle e^{s/2}\rangle_\pi$. Alternatively, starting from equilibrium, add the unit loop $v$ with probability $p(s)$, equal to 1 for $s<0$, $1/2$ for $s=0$, and 0 for $s>0$. This conditional-loop preparation has density $f_c=1+g(s)$, with
\begin{equation}
 g(s)=e^{s-2}p(s-4)-p(s).
 \label{eq:conditional}
\end{equation}
Each applied loop costs at most $2U$ and the unconditional probability of loop insertion is $1/2$. Both laws are invariant under $E\mapsto v-E$: completing the square gives this invariance for the tilted law, and pairing equilibrium configurations $E$ and $-E$ with complementary insertion decisions gives it for the conditional-loop preparation. Therefore
\begin{equation}
\begin{aligned}
 \langle E_e(0)\rangle_h&=\langle E_e(0)\rangle_c=v_e/2,\\
 \langle s(0)\rangle_h&=\langle s(0)\rangle_c=2.
\end{aligned}
 \label{eq:mean}
\end{equation}
All odd centered moments agree (and vanish), and both laws have the same conditional distribution of the field at each shared circulation level. The preparations differ only in their circulation marginal, including its even moments.

The distribution of the initial circulation now gives a prediction for the direction of the response. Let $K_u(j)$ be the conditional expectation under $\pi$ of $(e^{uQ_-}-e^{uQ_+})s$ given $s=j$. The map $E\mapsto v-E$ carries the Gibbs conditional law at $j$ to that at $4-j$, since the change of energy depends only on $s$. Combining these conditional laws with any symmetric circulation marginal $\nu(j)=\nu(4-j)$ having finite field moments gives the mean in Eq.~\eqref{eq:mean}, and
\begin{equation}
 D_\nu(u)=\sum_j \nu(j)\frac{K_u(j)+K_u(4-j)}{2}.
 \label{eq:criterion}
\end{equation}
Two preparations in this class with the same mean and opposite contrasts exist if and only if the symmetrized conditional response takes both signs on allowed circulation levels. A closed linear equation for the edge means, with coefficients fixed by source layout, gives the same trajectory for both preparations from their common initial mean. It therefore misses the reversal. A further construction on the $L=3$ torus fixes all edge means and the first nine moments of the scalar circulation while retaining opposite contrasts at $u=2$ (supplementary material, Sec.~2.2).

\section{When switching acceptance rules reverses the source ranking}
At fixed size $L$, source strength $\rho$ and observation time $u$, let $H_r=D_{f_h}^{(r)}(u)$ and $C_r=D_{f_c}^{(r)}(u)$ be the field-release and conditional-loop contrasts for acceptance rule $r$. Set $r=M$ for Metropolis and $r=B$ for Barker, whose acceptance probability is $a_B(\xi)=1/(1+e^\xi)$ for $\xi=\beta\Delta H_E$. Both rules use the same proposals and preserve the same Gibbs distribution. On each run choose the conditional-loop preparation with probability $q$ and the field release otherwise. Each rule therefore starts from exactly the same distribution $f_q=(1-q)f_h+qf_c$ at a given size. The fraction $q$ specifies which preparation is used. A conditional-loop run itself inserts a loop with probability $1/2$.

Equation~\eqref{eq:contrast} is linear in the initial density. Hence for every size,
\begin{equation}
 D_r(q)=(1-q)H_r+qC_r,\qquad
 D_M(q)D_B(q)<0\quad\Longleftrightarrow\quad\text{opposite source rankings}.
 \label{eq:mix}
\end{equation}
A zero contrast means equal responses at the two source locations under that rule. The mixture criterion requires only the two endpoint responses, including when the endpoints have the same sign. In the case observed here, $H_r<0<C_r$ for each rule, so
\begin{equation}
 q_r^*=\frac{|H_r|}{|H_r|+C_r},\qquad
 D_r(q)=(|H_r|+C_r)(q-q_r^*).
 \label{eq:threshold}
\end{equation}
Rule $r$ favors the right source below $q_r^*$ and the left source above it. Switching rules changes the ranking precisely in the open interval between their thresholds. The threshold increases when the magnitude of the right-favoring field-release contrast grows relative to the left-favoring loop contrast. This criterion applies without the conditional-equilibrium assumption used for the histogram prediction in Eq.~\eqref{eq:criterion}.

\begin{table}[htbp]
\centering
\caption{Source rankings at $\beta U=1$, $\rho=1/4$ and $u=0.5$. Positive $D$ means that the left source leaves the larger mean circulation. The $3\times3$ entries are deterministic enclosures for the full space of unbounded integer fields. For $4\times4$, the fixed-mixture contrasts use simultaneous 97.5\% intervals for both rules at $q=0.40$. The thresholds use a separate simultaneous 97.5\% band over both rules and all $q$. Both are nominal sampling intervals enlarged for numerical errors. For the fixed-mixture family, the 97.5\% level at each of the initial 256-batch and independent 1,024-batch runs gives at least 95\% nominal joint coverage by the union bound (supplementary material, Sec.~9.2). Here $q$ is the fraction assigned to the conditional-loop preparation.}
\label{tab:rankings}
\small
\begin{tabular}{llccll}
\hline
Size & Rule & $q_r^*$ (\%) & $10^3D_r(0.40)$ & \multicolumn{2}{c}{Larger response}\\
 & & & & 40\% & 50\%\\
\hline
$3\times3$ & Metropolis & $[43.23,43.40]$ & $[-0.0340,-0.0323]$ & Right & Left\\
 & Barker & $[32.90,36.38]$ & $[+0.0260,+0.0500]$ & Left & Left\\
$4\times4$ & Metropolis & $[53.06,57.10]$ & $[-0.18845,-0.13862]$ & Right & Right\\
 & Barker & $[40.93,45.23]$ & $[-0.03628,-0.00698]$ & Right & Left\\
\hline
\end{tabular}
\end{table}

On $3\times3$, the field-release and conditional-loop contrasts in units of $10^{-3}$ are enclosed by $[-0.4340,-0.4322]$ and $[0.5660,0.5676]$ under Metropolis, and by $[-0.2612,-0.2316]$ and $[0.4569,0.4722]$ under Barker (supplementary material, Table~S1). The change in acceptance reduces the magnitude of the right-favoring contrast proportionally more than the left-favoring one. This lowers the Barker crossing enough to put 40\% between the two crossings. On $4\times4$, the crossing estimates are 42.80\% for Barker and 54.79\% for Metropolis. At 40\% the conditional-loop endpoint must exceed $1.5|H_r|$ for the left source to give the larger response. On $3\times3$, Barker clears this ratio even at the lower bound ($0.4569/0.2612>1.74$). On $4\times4$, the Barker ratio falls to about $1.34$ ($0.39185/0.29322$); its crossing interval lies wholly above 40\%, so both rules favor the right source there. At 50\% they favor opposite sources (Table~\ref{tab:rankings}; supplementary material, Sec.~9). The $2\times2$ torus identifies the two source sites by periodicity. Thus $L=3$ is the smallest lattice with distinct source sites. Both crossing fractions increase from $L=3$ to $L=4$.

The rule change also changes the clock. At each signed energy increment $\xi=\beta\Delta H_E$, $a_B(\xi)/a_M(\xi)=1/(1+e^{-|\xi|})$: nearly energy-neutral moves are suppressed more strongly than large-energy moves. Consequently the accepted jump rates cannot all be obtained by applying one constant time scale to the Metropolis generator. To test how much this matters for the $3\times3$ result, we match the equilibrium mean number of accepted updates across rules. The Barker observation time $u_B=0.5$ then corresponds to $u_M\simeq0.3565413$. At $q=0.40$ the matched Metropolis contrast satisfies $10^3D_M\in[-0.05426,-0.04515]$, while $10^3D_B\in[0.0260,0.0500]$. The ranking reversal survives matching the equilibrium accepted-jump count. This isolates the limitation of a single global time adjustment: the rules assign different relative weights to individual energy changes (Sec.~\ref{sec:routes}). 

At $L=4,6,8$ the Metropolis estimates give $D_h<0<D_c$ at $u=0.5$, $\rho=1/4$ (Fig.~\ref{fig:main}). To strengthen the source to $\rho=4$ at fixed expected lattice-wide proposal count, shorten the observation time to
\begin{equation}
 u_r=\frac{1}{2}\frac{L^2+L+1/4}{L^2+L+4}.
 \label{eq:budget}
\end{equation}
The total attempt rate is $2\gamma(L^2+L+\rho)$. The amplified midpoint estimates $(10^3D_h,10^3D_c)$ are $(-3.481,3.942)$, $(-4.154,4.114)$, and $(-4.225,4.370)$ for $L=4,6,8$. The midpoint estimator uses reversibility to pair two independent half-time trajectories from a common equilibrium start, one for the preparation density and one for the probe. The integral estimator instead pairs the generator acting on the density with the evolved generator acting on the probe, integrating over times up to $u$ after cancellation of the constant and linear contrast terms (supplementary material, Sec.~3). Both estimators give simultaneous lower gain bounds above 2.56 for the field release and 4.42 for the conditional loop. The two-rule comparison covers $L=3,4$; the larger lattices $L=6,8$ establish the preparation-dependent ranking under Metropolis dynamics. The supplementary material gives the complete comparisons (Sec.~5) and a local-window analysis of linear response (Sec.~7.3).

\section{How accepted loop updates select the source ranking}
We first resolve the competing contributions under Metropolis dynamics, then use their energy dependence to explain the change in ranking under Barker acceptance. The generator can be written $Q_\pm=Q_s+\rho A_\pm+\kappa_R C_R+\kappa_L C_L$, with $(\kappa_R,\kappa_L)=(1,0)$ in the baseline model. Here $Q_s$ is the common ordinary-column generator, $A_\pm$ are unit-rate source generators, and $C_R,C_L$ are the unit-rate composite generators in the two horizontal orientations. Reflection preserves $s$, $\pi$ and the preparations, exchanges $A_-$ with $A_+$ and $C_R$ with $C_L$. Hence exchanging $\kappa_R,\kappa_L$ negates the contrast for every observation time; equal rates make it zero. The Gibbs law remains fixed under both controls. For $f$ depending only on $s$, the constant and linear terms vanish, and the expansion starts at quadratic order:
\begin{align}
 D_f(u)&=c_2[f]u^2+O(u^3),\\
 c_2[f]&=\frac{\rho(\kappa_R-\kappa_L)}{2}\notag\\
 &\quad\times\langle f,(A_d C_R+C_R A_d)s\rangle_\pi,
 \label{eq:curvature}
\end{align}
where $A_d=A_- - A_+$. Equation~\eqref{eq:curvature} follows by expanding the reversible bounded-rate generators and using reflection. The quadratic term measures the interaction between the source and composite dynamics. For Metropolis acceptance at $L=3$ and $\rho=1/4$, deterministic enclosures give $10^3c_2[f_h]\in[-7.046,-7.023]$ and $10^3c_2[f_c]\in[6.112,6.126]$ (supplementary material, Sec.~9.3). The field release therefore favors the right source and the conditional loop the left already at sufficiently short positive observation times. The separate finite-time enclosures above establish their signs at $u=0.5$.

\begin{figure}[tbp]\centering
\includegraphics[width=\textwidth]{mechanism.pdf}
\caption{Origin of the opposite contrast under Metropolis acceptance. (a) Symmetrized conditional response $\bar K_u(j)=[K_u(j)+K_u(4-j)]/2$ at $j=2+r$ and (b) marginal probability of $r=|s-2|$ for the two preparations, on $L=3$, $\rho=1/4$, $u=0.5$. The green band ($r\le2$) and pink band ($3\le r\le6$) mark positive central and negative intermediate-tail values. The positive $r=7$ group has very small weight. Energy cutoff $H_E/U=34$ (consistent with 26). (c) Accepted-increment channel contrasts for the matched-proposal protocol on $L=8$, $\rho=4$, $u=u_r$ (colors as in (b)). Error bars denote one batch standard error; simultaneous intervals for the total contrast are shown in Fig.~\ref{fig:main}.}
\label{fig:mechanism}
\end{figure}
Writing $s_{x,y}=E\cdot v_{x,y}$, the inverse of the probe-centered composite reduces $s$ by 9 and costs $U(12-2s+s_{1,0})$, while a forward neighboring composite reduces $s$ by 6 and costs $U(12-s+2s_{-1,0})$. At fixed neighboring circulations the former cost falls twice as fast with increasing $s$. Consequently the distribution of the prepared circulation changes the competition of accepted channels, despite the identical mean field and orientation-insensitive second proposal moment.

On the $L=3$ torus, the symmetrized kernel evaluated at energy cutoffs 26 and 34 is positive for $r\le2$ and negative for $3\le r\le6$ [Figs.~\ref{fig:mechanism}(a,b)]. The probability of $r\ge3$ is approximately 19.2\% for the field-release law and 2.14\% for the conditional-loop preparation. At $u=0.5$, the center and tail contributions in units of $10^{-3}$ are $(0.546,-0.979)$ and $(0.665,-0.098)$, respectively. At $r=7$ the response is positive again, with probabilities of just 0.0825\% and 0.00151\%. The total tail contribution stays negative.

To identify which moves contribute to the amplified response, we measured the signed increments from accepted Metropolis moves at $\rho=4$, $u=u_r$ on $L=4,6,8$. Each trajectory's final circulation minus its initial circulation equals its sum of accepted increments, so the channel contrasts add exactly in expectation. A separate channel-resolved simulation with independent seeds yields opposite center-channel contributions for the two preparations on every tested size. For $L=8$, the field-release centered and neighboring contributions are approximately $-0.0121$ and $+0.0119$, versus $+0.00535$ and $+0.00284$ for the conditional-loop preparation [Fig.~\ref{fig:mechanism}(c)]. These competing currents nearly cancel for the field-release preparation. The residual direction signal is therefore sensitive to the balance of activated channels. For the channel decomposition $E_0$ is sampled from $\pi$ before the preparation weight is applied. The reflection-paired channel decomposition (supplementary material, Sec.~3) weights inversion-related starts by the odd part of the density. Grouping by $|s(E_0)|$ combines these two signs. In Fig.~\ref{fig:mechanism}(a,b), by contrast, $|s-2|$ measures distance from the mean after preparation. We find that $|s(E_0)|\ge6$ supplies most of the negative field-release signal. Starts with $|s(E_0)|\le5$ supply most of the positive conditional-loop signal (supplementary material, Sec.~6). The net contrast is about 0.35--0.58\% of the residual mean circulation in these tests, reflecting the balance between competing contributions. Averaging repeated preparations resolves this residual contrast (Fig.~\ref{fig:main}).

An additional numerical control uses both composite orientations, with total rate fixed and $\kappa_R : \kappa_L=3:1$. At $\rho=4$, $u=0.5$, the field-release contrast is negative and the conditional-loop contrast positive on $L=4,6,8$ within the uncertainty intervals of that control (supplementary material, Sec.~7). At the two sampled endpoints, $\beta U=0.2$ and 2, the contrasts are smaller in magnitude than at $\beta U=1$ and their intervals leave the joint sign unresolved. At $u=0.25$, the $L=4$ baseline-rate scan resolves opposite signs at all six tested inverse temperatures from $\beta U=0.35$ to 1.5 (supplementary material, Sec.~7.1).

\section{When energy-dependent acceptance changes the preferred source}\label{sec:routes}
A single common energy-change magnitude gives an exact control with no ranking reversal after matching the clock. Write $\delta=|\beta\Delta E|$. Barker multiplies the corresponding Metropolis jump rate by $w(\delta)=(1+e^{-\delta})^{-1}$. If every allowed jump in both layouts has the same $\delta$, each Barker generator equals the Metropolis generator times the same constant. Matching that clock then gives identical source rankings at every observation time. With several energy changes present, an exact short-time sign criterion follows from the leading order at which the two source layouts give different responses.

For a finite reversible jump process with symmetric proposal rates, group the Metropolis generator in each layout by $\delta$, retaining each group's diagonal exit-rate term. In the coefficient of $t^k$ for the left-minus-right response, write $T_{\boldsymbol\delta}$ for the signed contribution of an ordered sequence $\boldsymbol\delta=(\delta_1,\ldots,\delta_k)$. Barker multiplies this contribution by $W_{\boldsymbol\delta}=\prod_{i=1}^k w(\delta_i)$. Terms with the same unordered multiset of energy magnitudes have the same weight, so we may sum them before separating positive and negative contributions. Suppose all lower orders vanish for both rules. Let $P$ and $N$ denote the total positive and absolute negative Metropolis contributions, and let $\bar W_+$ and $\bar W_-$ be the corresponding means of $W_{\boldsymbol\delta}$ weighted by contribution magnitude. When both totals are positive, the leading coefficients have opposite signs precisely when
\begin{equation}
 \min(1,\bar W_-/\bar W_+)< P/N <
 \max(1,\bar W_-/\bar W_+).
 \label{eq:energytest}
\end{equation}
Indeed the two coefficients are $P-N$ and $P\bar W_+-N\bar W_-$. The strict inequalities fix the rankings at sufficiently short positive times. When a leading coefficient vanishes, the first nonzero higher-order coefficient, if present, fixes the corresponding short-time sign. Section~10 of the supplementary material gives the operator proof and a bound on its time remainder. Whenever the strict criterion holds, the source ranking reverses at sufficiently short positive times even though Barker reduces every individual jump rate.

\paragraph{Two updates on the charge-conserving lattice.}
For the $3\times3$ probe, reflection cancels the linear contrast. Equation~\eqref{eq:curvature} gives the two-update contributions to the quadratic term. At a conditional-loop fraction of 52\%, the enclosures for $10^3 c_2$ are $[-0.1960,-0.1942]$ under Metropolis and $[0.0758,0.0776]$ under Barker. These opposite short-time signs are invariant under a positive constant clock rescaling for either rule. Grouping contributions by unordered energy pair gives $P/N\in[0.98441,0.98469]$ and $\bar W_-/\bar W_+\in[0.97522,0.97589]$, with deterministic error bounds (supplementary material, Sec.~10.2). These intervals satisfy Eq.~\eqref{eq:energytest} directly. Since every product weight is below one for finite energy changes, reweighting a negative Metropolis term increases the coefficient and reweighting a positive term decreases it. Consider terms for which the smaller of the two absolute energy changes is one thermal unit, $\min(\delta_1,\delta_2)=1$. This group contributes between $+0.3941$ and $+0.3976$ to the change in $10^3 c_2$ on switching rules. It alone outweighs the full negative Metropolis coefficient. The groups with minimum zero and one have negative net Metropolis contributions and positive changes, whereas the group with minimum two has a positive net Metropolis contribution and a negative change (supplementary material, Sec.~10). At 40\% both rules initially favor the right source. Deterministic bounds at $u=0.30$ and $0.40$ give $10^5D_B\in[-1.219,-0.489]$ and $[0.400,1.253]$, respectively, so the Barker response changes sign in $(0.30,0.40)$. Metropolis favors the right source at both endpoints. The 40\% example thus resolves a time-dependent change in the preferred source; the 52\% example establishes opposite signs of the quadratic coefficients. Section~11 of the supplementary material gives the bounds for the unbounded integer fields.

\section{Discussion}
The observation time determines the value of measuring direction. At $t=1$ the equilibrium weight and escape rate of each well can agree across two kinetic schemes that call for opposite interventions. At $t=4$ all compatible schemes give the same decision. The distinction matters when a detector stores only occupation and dwell summaries. A time-ordered record that already resolves each jump contains the additional branching count. In a multiwell trap one could retain that count during passive calibration, add the chosen reversible channel and test the predicted occupation at the specified time after release. This protocol requires resolved exits, Markov dynamics on the known ring and control of the added rate. A change in well depth would also change the equilibrium weights. The trial comparison prices starts and observation time, leaving the hardware cost of resolving a first jump separate.

The temperature theorem separates the shortest-path weight from a correction for time spent along the route. The latter has a term linear in inverse temperature that survives when the target is made absorbing. Thus the first switch already reflects the dynamics before arrival. Subsequent escape affects the measured occupation at finite time. Both models compare local interventions that share an equilibrium law. On the lattice, the sign of the circulation contrast can change with the preparation or with the acceptance rule. The short-time criterion in Eq.~\eqref{eq:energytest} identifies how acceptance reweights the energy changes that contribute to the contrast.

For a mixture of two preparations, measuring the left-minus-right contrast for each pure preparation under each rule determines the fractions for which the rankings disagree at a chosen size and observation time. The matched edge means do not determine this ranking. The circulation histograms explain the endpoint difference in the present model: under Metropolis acceptance the field release places enough weight on intermediate fluctuations to favor the right source, whereas the conditional loop concentrates weight near the center and favors the left. The deterministic $40\%$ comparison on $L=3$ establishes that even a common initial distribution does not fix the ranking when the accepted dynamics change. At a new size, the two pure-preparation responses under each rule determine its ranking at any mixture fraction and locate the crossing when the endpoints have opposite signs. Given the initial ensemble, probe and proposal rates, Eq.~\eqref{eq:energytest} identifies which energy-resolved contributions set the early ranking. In the two-route family, matching the two energy profiles makes the source contrast vanish by reflection at every time. Quantum links \cite{Chandra} and coherent ring exchange \cite{DaiRing} provide related settings for constrained loop updates. On the unbounded-field lattice the deterministic time brackets establish a change of preference at fixed preparation, while the exact mixture and energy criteria determine the reversal conditions for the corresponding responses.

\section{Computational methods and verification}\label{sec:checks}
The simulation and plotting code and the symbolic and numerical checks were developed with assistance from OpenAI ChatGPT (GPT-6.2) and OpenAI Codex. For the Barker calculation on the three-by-three lattice, a second implementation enumerated the retained height configurations by summing bond energies directly. At energy cutoff 32 it reproduced all 689,023 configurations and their energies, and the fixed-time bounds preserved the signs found at cutoff 30. The energy-pair decomposition uses 866,467 configurations at cutoff 34 and is checked at cutoff 32. The bounds include the contribution of configurations outside the cutoff. The $4\times4$ acceptance comparison used an initial 256-batch run and an independent 1,024-batch run, with paired rules within each batch. The independent 1,024-batch run supplies the intervals in Table~\ref{tab:rankings}. The midpoint calculation provides a separate estimator with the same Gibbs sampler and transition tables. Sections~2--5 and 9 of the supplementary material describe deterministic errors, sampling uncertainty and the simultaneous bands. Section~10 gives the energy-resolved checks and the independent rate-matrix calculation for the route model, including bounds for the temperature scan. Section~11 gives the next-order derivation, the two-crossing theorem, deterministic brackets at observation time $t=1$, and the bounded lattice time scan. Section~12 gives the conductance intervals, the binomial decisions and the cost of resolving the two entrances. We checked the occupation probabilities independently by matrix exponentiation and by summing powers of a stochastic matrix with a bounded remainder. The author recalculated the two first-jump error probabilities and the lower bound on equal-prior target-occupation error in the finite-trial comparison.

\section*{Data availability statement}
The numerical inputs, batch results, verification programs and plotting code supporting this study are included in the supplementary source and data archive. Its README gives the commands for reproducing the calculations and figures.

\section*{Acknowledgements}
This work received no external funding.

Google Gemini provided language editing.

\subsection*{AI disclosure}
OpenAI ChatGPT (GPT-6.2) and OpenAI Codex assisted with mathematical exploration, literature searches, manuscript drafting and language editing, code development (including plotting), and symbolic and numerical checks. The author has verified the main conclusions, analytical methods, and computational procedures and takes responsibility for the manuscript and its scientific interpretation.

\section*{Conflict of interest}
The author declares no conflicts of interest.

\input{supplement_body.tex}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25446187}.
\end{document}

%% file: supplement_body.tex
\clearpage
\begingroup
\section*{Supplementary Material}
\ifcsname c@section\endcsname\setcounter{section}{0}\fi
\ifcsname theHsection\endcsname\renewcommand{\theHsection}{supp.\arabic{section}}\fi
\ifcsname c@subsection\endcsname\setcounter{subsection}{0}\fi
\ifcsname theHsubsection\endcsname\renewcommand{\theHsubsection}{supp.\arabic{subsection}}\fi
\ifcsname c@equation\endcsname\setcounter{equation}{0}\fi
\ifcsname theHequation\endcsname\renewcommand{\theHequation}{supp.\arabic{equation}}\fi
\ifcsname c@figure\endcsname\setcounter{figure}{0}\fi
\ifcsname theHfigure\endcsname\renewcommand{\theHfigure}{supp.\arabic{figure}}\fi
\ifcsname c@table\endcsname\setcounter{table}{0}\fi
\ifcsname theHtable\endcsname\renewcommand{\theHtable}{supp.\arabic{table}}\fi
\ifcsname c@proposition\endcsname\setcounter{proposition}{0}\fi
\ifcsname theHproposition\endcsname\renewcommand{\theHproposition}{supp.\arabic{proposition}}\fi
\ifcsname c@theorem\endcsname\setcounter{theorem}{0}\fi
\ifcsname theHtheorem\endcsname\renewcommand{\theHtheorem}{supp.\arabic{theorem}}\fi
\ifcsname c@lemma\endcsname\setcounter{lemma}{0}\fi
\ifcsname theHlemma\endcsname\renewcommand{\theHlemma}{supp.\arabic{lemma}}\fi
\ifcsname c@corollary\endcsname\setcounter{corollary}{0}\fi
\ifcsname theHcorollary\endcsname\renewcommand{\theHcorollary}{supp.\arabic{corollary}}\fi
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theequation}{S\arabic{section}.\arabic{equation}}
\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}

\section{Preparation identities and local rate control}
Pin one height to zero. The positive pinned Laplacian is $A_0$, so the stationary density on integer heights is proportional to $\exp(-h^TA_0 h/2)$ at $\beta U=1$. The full plaquette circulations satisfy $z=Ah$ with $A=CC^T$. An ordinary height increment changes energy by $2\pm z_i$ in units of $U$. A composite at site $i$ with neighbor $j$ changes energy by $12\pm(2z_i-z_j)$. These formulas follow from $\|v_i\|^2=4$ and $v_i\cdot v_j=-1$. The composite moves preserve the periodic row label since $2\cdot 2^x-2^{x+1}=0$ modulo $2^L-1$, including at the wrap. In the quotient of the row height lattice by the composite shifts, the ordinary shift at $x=0$ generates the remaining cyclic quotient. A single ordinary site on each row therefore suffices for irreducibility on the height lattice modulo the common shift. Each inverse move has the same attempt rate, so detailed balance holds.

For the conditional-loop preparation, if the final field is $E$, the contribution without loop insertion is $\pi(E)[1-p(s)]$, while the contribution with loop insertion is $\pi(E-v)p(s-4)$. Since $\pi(E-v)/\pi(E)=e^{s-2}$, the density relative to $\pi$ is $1+g(s)$. The two initial probability measures are mapped into themselves by $E\mapsto v-E$. For the tilted measure, $H_E/U-s/2=\|E-v/2\|^2/2-1/2$. For the conditional-loop preparation, $p(-s)=1-p(s)$, so pairing starts $E,-E$ and complementary decisions proves the same identity. In particular, all odd centered moments vanish and every edge mean equals $v_e/2$. The tilted and conditional densities depend only on $s$. At a shared value of $s$ they therefore have identical conditional distributions of the whole field. For a symmetric marginal $\nu(j)=\nu(4-j)$, the energy change under $E\mapsto v-E$ is $2-s$ in units of $U$, constant within each level. This proves the conditional pairing and the convex combination criterion in the main article. Positive and negative values of its symmetrized kernel give corresponding two-point symmetric marginals. Any closed linear dynamics of the full vector of means with preparation-independent coefficients for a specified layout must preserve the equality of the two mean trajectories; it cannot produce the two opposite contrasts.

Let $R$ denote the reflection across the probe column, acting on heights by $h_{x,y}\mapsto h_{-x,y}$. It leaves $H_E$ and $s$ invariant. In the notation of the main article, $R Q_s R=Q_s$, $R A_- R=A_+$, $R C_R R=C_L$. The Gibbs inner product and any function of $s$ are invariant. This gives
\begin{equation}
 D_f(u;\kappa_R,\kappa_L)=-D_f(u;\kappa_L,\kappa_R).
\end{equation}
Expanding $P_u=e^{uQ}$, the difference of the linear terms is $\rho\langle f,A_d s\rangle_\pi=0$. At quadratic order, the common terms cancel; the ordinary-only terms cancel under reflection, and the two composite-source cross terms are opposite under reflection. Thus $c_2[f]=\rho(\kappa_R-\kappa_L)\langle f,(A_d C_R+C_R A_d)s\rangle_\pi/2$. The same identity holds for $f=s$ when used as an autocorrelation rather than as a density. The generators have bounded attempt rates, hence are bounded on $L^2(\pi)$ by reversibility. This justifies expansion for the square-integrable functions used here. This identity fixes the dependence of the quadratic coefficient on orientation imbalance; higher time orders govern the remaining response.

The unweighted second proposal moment for the composites is the same under orientation reversal: summing $(2v_i-v_j)(2v_i-v_j)^T$ over all sites gives $5\sum_i v_iv_i^T-2\sum_i(v_i v_j^T+v_jv_i^T)$, invariant under interchanging predecessor and successor. The identity concerns proposed jumps; field-dependent acceptance resolves the orientation. The fourth-moment example in the main article is obtained from a row with plaquette contractions $(1,2,-3,0,\ldots)$ and zero contractions elsewhere. The image of the edge-to-face boundary map on a connected torus is the zero-sum plaquette space, so such a real edge test vector exists. For $L\ge4$, the nonzero right-oriented contractions are $0,7,-6,-1$ (including zero for the first pair), and the left-oriented contractions are $2,3,-8,3$, up to permutation and zeros. Both squared sums are 86, whereas the fourth sums are 3698 and 4274. Thus the two composite proposal distributions in this example agree to second order and differ at fourth order. The accepted drift and second moment depend on the state and orientation.

\section{Deterministic small-lattice benchmarks}
On $L=3$, fix one reference height and retain the $866467$ configurations with $H_E/U\le34$. Uniformization at rate 32 in scaled time propagates the terminal circulation and the probability of leaving the retained states, with exits treated as absorbing. Completing the square and Poisson summation give $\langle e^{as}\rangle_\pi\le e^{2a^2}$ and $\pi(|s|\ge k)\le2e^{-k^2/8}$. The initial energy tail, terminal circulation capped at magnitude 20, omitted Poisson terms (after order 650), transition rounding and numerical summation errors enter the intervals. The conditional-loop preparation is included via its initial density. The executable methods, interval records, and diagnostics are in \texttt{evidence/small\_lattice/}. These are deterministic interval calculations. At $u=0.5$, the contrasts are
\begin{align}
 D_h&\in[-0.000433974886,-0.000432296065],\\
 D_c&\in[0.000566001669,0.000567558682].
\end{align}
The two circulation variance estimates are 4.05517 and 1.95647. Mixtures of the two preparations preserve their common mean and interpolate the directional response linearly. The zero lies at a conditional-loop fraction in $[0.43235,0.43399]$.

For $f_a=e^{as}/Z_a$, inversion pairs $s=k$ and $s=-k$, giving $D_a=2\sum_{k\ge1}\sinh(ak)J_k/Z_a$, where $J_k=\langle\mathbf{1}_{s=k},(P_--P_+)s\rangle_\pi$. At $u=2$, the $|s|\le5$ group contributes positively and the $|s|\ge6$ group negatively at both $a=1/4$ and $a=1$. The high-group weight increases from 1.07\% to 20.95\%. The total signs are fixed by the deterministic intervals. The finite-cutoff diagnostics decompose the contrast by integrating the signed circulation increments of accepted moves. At $a=1$, the high group gives about $-0.01723$ through the probe-centered composite, $+0.00540$ through the neighboring composite, and positive remaining contributions whose total does not cancel the negative contribution. At low circulation the two composites contribute positively. The conditional acceptance estimates for the inverse centered move at $s=3,6$ are about 0.0263 and 0.842. For this $L=3$ tilted-preparation test, individual channel values describe the retained-state decomposition; total group intervals include truncation bounds.

\paragraph{Changing the acceptance rule at fixed time.}
We retain the $3\times3$ periodic lattice, $\beta U=1$, the weak-source ratio $\rho=1/4$, both original preparations and the observation time $u=1/2$. Only the acceptance probability changes, to $a_B(\xi)=(1+e^\xi)^{-1}$ for $\xi=\beta\Delta H_E$. Since $a_B(\xi)/a_B(-\xi)=e^{-\xi}$, the Gibbs law is unchanged. Table~\ref{tab:barker} compares the unbounded integer-field dynamics on this finite spatial lattice. The last line is a consequence of linearity in the initial law. A mixture trial draws one of the two preparations before the evolution.

\begin{table}[htbp]\centering\small
\caption{Left-source minus right-source mean circulation at fixed time on the $3\times3$ lattice. All intervals enclose $10^3D$ and are rounded outwards.}\label{tab:barker}
\begin{tabular}{lrr}\toprule
Preparation & Metropolis & Barker\\\midrule
Field release (FR) & $[-0.4340,-0.4322]$ & $[-0.2612,-0.2316]$\\
Conditional loop (CL) & $[0.5660,0.5676]$ & $[0.4569,0.4722]$\\
$0.6\,\mathrm{FR}+0.4\,\mathrm{CL}$ & $[-0.0340,-0.0323]$ & $[0.0260,0.0500]$\\\bottomrule
\end{tabular}
\end{table}

For the Barker calculation let $V=H_E/U$, and stop a path on its first exit from $V\le30$. There are 518,221 retained configurations. Write $s_M=\max(-M,\min(s,M))$ with $M=20$. For each source location we propagate the two nonnegative bounded observables $M+s_M$ and $M-s_M$ on the stopped chain, assigning zero after exit. Dropping exited paths gives lower bounds for both full-chain observables. If $l_+$ and $l_-$ are the two lower bounds conditional on starting inside the cutoff and $\epsilon_f$ bounds the initial mass outside, the mean of the capped observable in the full chain belongs to
\[
 \big[(1-\epsilon_f)l_+-M,\quad M-(1-\epsilon_f)l_-\big].
\]
This bracket includes paths starting outside and paths that leave and return. We subtract the upper bound on the right-layout mean from the lower bound on the left-layout mean, and vice versa, to obtain the interval for $D$.

To bound $\epsilon_f$, the pinned lattice has eight independent integer heights. For $0<z<1$, Poisson summation for its Gaussian partition sum gives $Z(z)/Z(1)\le z^{-4}$; shifting the Gaussian center cannot increase $Z(z)$. Applying the exponential Markov bound to $V>30$ gives, at $z=1/5$,
\[
 \epsilon_h\le z^{-4}e^{-30(1-z)+1/(2z)},\qquad
 \epsilon_c\le (1+e^2/2)z^{-4}e^{-30(1-z)} .
\]
Here completing the square gives the extra factor for the tilt, and $1+e^2/2$ bounds the conditional-loop density. The resulting upper bounds are $2.875\times10^{-7}$ and $1.108\times10^{-7}$. Reversibility and $L^2(\pi)$ contraction bound the error from capping the terminal circulation by $\|f\|_{2,\pi}\|s-s_M\|_{2,\pi}$. Using $\pi(|s|\ge j)\le2e^{-j^2/8}$, $\|f_h\|_{2,\pi}\le e$ and $\|f_c\|_{2,\pi}\le1+e^2/2$ gives an error below $10^{-9}$ for each mean.

Uniformization uses rate 32. The retained Poisson terms have orders 0 to 96 and mean 16. We round nonnegative off-diagonal probabilities down and subtract upper bounds on all outgoing probabilities to form each diagonal, including jumps beyond the energy cutoff. Probabilities and Poisson weights use a grid of $2^{-33}$ and observables a grid of $2^{-24}$. Each matrix product is rounded down. Initial weights have rational upper and lower bounds obtained by bracketing exponentials; dividing by the upper bound on their finite normalization preserves the direction of the inequality. The code checks accumulator sizes. A second computation at cutoff 32 (689,023 states) gives narrower intervals with the same signs for both preparations and their mixture. A separate enumeration adding the 18 bond energies directly verifies every retained configuration and its energy at both cutoffs. The archived records give the per-layout mean bounds and the checks. The interval for the conditional-loop fraction at which the mixed response vanishes is $[0.3290,0.3638]$ under Barker and $[0.4323,0.4340]$ under Metropolis. The choice $2/5$ lies between the two intervals. Section~\ref{sec:mixthresholds} derives the threshold and compares it across two sizes.

\subsection{Conditional kernel for the two matched-mean preparations}
For Metropolis acceptance at $L=3$, $\rho=1/4$ and $u=0.5$, we propagate the capped terminal observable by uniformization with absorption on first exit at energy cutoffs 26 and 34. The Poisson mean is 16; retain orders 0 through 96. Group the propagated values by energy and initial circulation and sum their equilibrium weights. Division by the initial circulation probability gives the conditional kernel on the retained state set. The main article plots the cutoff-34 conditional kernel and circulation-group probabilities. The interval certificates bound the total contrasts. For $r=|s-2|\le7$ the two cutoffs give kernel values differing by less than $1.02\times10^{-7}$. The full field-release and conditional contrast estimates differ by less than $1.6\times10^{-9}$ between the cutoffs and are consistent with the total-response certificates above. The probability mass and weighted contributions computed with the cutoff-34 Gibbs law are:
\begin{center}\begin{minipage}{\linewidth}\centering\small
\refstepcounter{table}\label{tab:initialweights}\textit{Table~\thetable: Initial-circulation weights and contrast contributions at $L=3$.}\par\smallskip
\begin{tabular}{lrrr}\toprule
Preparation & $\Pr(r\ge3)$ & $10^3 D_{r\le2}$ & $10^3 D_{r\ge3}$\\\midrule
Field release & 0.19217 & 0.54620 & $-0.97933$\\
Conditional loop & 0.02135 & 0.66523 & $-0.09845$\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
The preparation probabilities weight the circulation groups; FR denotes field release and CL denotes conditional loop. The tail term is the full contrast minus the central contribution, rather than the sum of only the displayed radii. The conditional kernel changes sign more than once. At $r=7$, the two levels are $s=-5$ and $s=9$: their conditional contrasts are approximately $0.00740$ and $0.01000$, giving $\bar K_u(9)\simeq0.00870$. Their combined probabilities under FR and CL are $8.25\times10^{-4}$ and $1.51\times10^{-5}$; the contributions to the tail sum are $7.18\times10^{-6}$ and $1.31\times10^{-7}$. Both are included in the negative net tail contributions in the table. These circulation-group estimates at finite cutoff quantify the second sign change. Code and both cutoff files are included in \texttt{evidence/mechanism\_diagnostics/}.

\subsection{A matched higher-moment counterexample}
Matching just the first moment is not the only example. For each nonnegative integer $r$, let $\mu_r$ be an equal mixture of the Gibbs laws conditional on $s=2-r$ and $s=2+r$ (only $s=2$ for $r=0$). The reflection about $v/2$ proves the matched-mean identity of the main article for each $\mu_r$; odd centered moments of the field vanish. At $L=3$, define mixtures A and B by the following rational weights with denominator 2275 (unlisted radii have zero weight):
\begin{center}\begin{minipage}{\linewidth}\centering\small
\refstepcounter{table}\label{tab:momentweights}\textit{Table~\thetable: Numerators of the two preparation weights (common denominator 2275).}\par\smallskip
\begin{tabular}{rrrrrrr}\toprule
$r$&0&1&2&4&5&6\\\midrule
A&1386&0&825&0&64&0\\
B&0&2112&0&154&0&9\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
Their centered moments of $s$ through degree nine agree exactly: the even moments of degrees $0,2,4,6,8$ are $1,28/13,304/13,6016/13,144064/13$. The odd moments are zero. At $\rho=1/4$ and $u=2$, propagating the deterministic circulation-group intervals by division by equilibrium probabilities and these exact weights gives $D_A\in[3.4262,3.6926]\times10^{-4}$ and $D_B\in[-4.5311,-4.2263]\times10^{-4}$, with outward rounding. The propagated intervals include the deterministic circulation-group error bounds. Separate reflected-cutoff propagation gives compatible estimates. This $L=3$ construction matches the scalar circulation moments through degree nine and every edge mean. The evidence and code are in \texttt{evidence/mechanism\_diagnostics/moment\_matching/}.

For the unweighted linear response $X(u)=\langle s,(P_--P_+)s\rangle_\pi$, the deterministic intervals at four observation times, in units of $10^{-6}$, are $[-30.97,-18.70]$, $[58.24,70.51]$, $[-81.06,-68.77]$, and $[273.89,286.21]$ at $u=0.35,0.5,4,11$, respectively. Self-adjointness implies a positive spectral measure for each autocorrelation. Continuity forces at least three positive-time zeros separating these alternating signs.  

\section{Finite-time estimators for the two preparations}
Write $H(s)=\sinh(s/2)$ and $F(s)=[g(s)-g(-s)]/2$. Because inversion leaves the generators and $\pi$ invariant and $s$ is odd, define $N_H=\langle H,(P_--P_+)s\rangle_\pi$ and $D_c=\langle F,(P_--P_+)s\rangle_\pi$. Then $D_h=N_H/Z$. We use the deterministic interval $1.601<Z<1.649$ for every size in this study. Pin a height away from the probe. Conditional on all heights except the probe height, its circulation has the form $s=4h_0+r$, with conditional weight proportional to $\exp(-s^2/8)$. Write $\Theta(r)=\sum_{k\in\mathbb Z}\exp[-(4k+r)^2/8]$. Completing the square gives the conditional tilted normalizer $e^{1/2}\Theta(r-2)/\Theta(r)$. Poisson summation yields
\begin{equation}
\Theta(r)=\sqrt{\pi_{\rm circ}/2}\left[1+2\sum_{n\ge1}e^{-\pi_{\rm circ}^2 n^2/2}\cos(\pi_{\rm circ}nr/2)\right],
\end{equation}
where $\pi_{\rm circ}$ is the circle constant. Let $a_0=73/10000$. Since $\exp(-\pi_{\rm circ}^2/2)<a_0$ and $n^2\ge1+3(n-1)$ for $n\ge1$, the sum of the positive Fourier magnitudes is at most $S=a_0/(1-a_0^3)$. Therefore $Z\ge e^{1/2}(1-2S)/(1+2S)>1.601$ uniformly in the exterior. The upper bound $Z\le e^{1/2}<1.649$ follows from the full-lattice discrete Gaussian moment bound. The rational Taylor checks and interval propagation are in \texttt{normalizer.py}. This deterministic interval is propagated through the unnormalized numerator intervals without widening the simultaneous interval family. The normalization factor cancels from all gain ratios at a given $L$. We use four layouts (right composite, left source; right composite, right source; left composite, left source; left composite, right source) with coefficients $\sigma=(+1,-1,-1,+1)/2$. By the reflection identity their weighted contrast has the same expectation as the original two-layout comparison. Coupled clocks and acceptance draws are used across layouts, with independent trajectory branches conditional on each equilibrium start. Within each layout this preserves the intended marginal dynamics.

\subsection{Integral estimator}
For the reflection-invariant functions $f=H(s)$ and $f=F(s)$ above, the contrast and its first derivative vanish at $u=0$. Since $Q$ is self-adjoint, $d^2\langle f,P_u s\rangle_\pi/du^2=\langle Q f,P_u Qs\rangle_\pi$. Taylor's formula with integral remainder gives
\begin{equation}
 N_f(u)=\tfrac{u^2}{2}\sum_a\sigma_a\,\mathbb E[(Q_af)(E_0)(Q_as)(E_V)],
\end{equation}
where $E_0\sim\pi$ and $V$ has density $2(u-v)/u^2$ on $[0,u]$. The attempt clock has rate $\lambda=2(L^2+L+\rho)$. For $\mu=\lambda u$ the integrated Poisson count has weights
\begin{equation}
 p_k=\frac{2}{\mu^2}\big[\mu T_k-(k+1)T_{k+1}\big],\qquad T_k=1-e^{-\mu}\sum_{j=0}^k \frac{\mu^j}{j!}.
\end{equation}
This formula follows by integrating the Poisson probabilities against the triangular time density. The number of proposed updates is sampled directly from these weights. With $n$ independent starts and $m$ trajectory branches per start, the integer accumulator uses the scale $u^2/(4nmV_0^2)$, where $V_0=2^{32}$ is the generator-value grid.

\subsection{Midpoint estimator}
Reversibility gives $\langle f,P_u s\rangle_\pi=\langle P_{u/2}f,P_{u/2}s\rangle_\pi$. For $m$ conditionally independent half-time trajectories from each equilibrium midpoint, the unbiased distinct-pair statistic is
\begin{equation}
 \frac{(\sum_j f_j)(\sum_j s_j)-\sum_j f_js_j}{m(m-1)}.
\end{equation}
The layout combination uses the integer scale $1/[2nm(m-1)V_0]$. The two methods use disjoint prespecified seeds but share the sampler, transition kernel and precomputed probability tables. 

\section{Numerical bias certificate}
The numerical implementation uses bounded integer probability tables and accumulators. This section separates the deterministic expectation-level numerical bias from the statistical sampling uncertainty. We derive the bounds for independent uniform integer draws and use fixed-seed Xoshiro pseudorandom draws in the simulations.

\subsection{Gibbs sampling}
Use an exact rational $LDL^T$ factorization of $A_0$; write its residuals as $t_i=h_i+\sum_{j>i}L_{ji}h_j$. For each geometry $1.98<D_i\le4$ and $n_h=L^2-1\le63$. The Gibbs energy is $\sum_i D_i t_i^2/2$. Sample descending $i$, let $\mu_i=-\sum_{j>i}L_{ji}h_j$, take a nearest integer $a_i$, and use the 13 candidates $h_i=a_i+k$, $-6\le k\le6$. Put $e_i=a_i-\mu_i$ and $w_i(k)=\exp[-D_i(k+e_i)^2/2]$. A common row envelope, not the candidate-dependent normalization, is used. If any row rejects, discard the whole triangular attempt. The product of accepted row probabilities is therefore proportional to the Gibbs density on the retained window.

Set $W=Q_0=2^{60}$ for the probability and parameter grids. The exact center is evaluated with two 30-bit stages. Quantizing $D_i,e_i$ and the square introduces an argument error below $100/Q_0$ because $|k+e_i|\le6.5$, $D_i\le4$. Since $e^{-x}$ is 1-Lipschitz for $x\ge0$, the corresponding weight error is at most $100/W$. To evaluate the exponential, construct the lower grid for $e^{-j/256}$ from rational alternating-series bounds for $e^{-1/256}$ on a $2^{100}$ intermediate grid. For $j\le12288$ the accumulated recurrence and final floor error are below $2/W$. For an argument below 48, use the fifth-degree alternating Taylor polynomial for the residual in $[0,1/256)$; the omitted term is below $6/W$ and rounding errors plus the multiplication are conservatively covered by $32/W$ for the entire exponential calculation. For arguments at least 48, returning zero incurs less than $1/W$. Thus each row weight has absolute error at most $132/W$.

Writing $B=132$, the integer envelope is $C_i=\sum_{k=-6}^6 w_{i,\mathrm{grid}}(k;0)+26B+16$ (grid values are integer weights). Poisson summation gives $Z_i(\mu)\le Z_i(0)$ for the infinite row normalization; the centered omitted weight is less than $16/W$. Hence $C_i/W\ge Z_i(0)$ and its excess over $Z_i(0)$ is at most $(39B+16)/W$. The ratio $Z_i(\mu)/Z_i(0)$ exceeds 0.97: the nonzero Poisson modes are bounded by $S\le e^{-4.9}/(1-e^{-4.9})$ and the ratio is at least $(1-2S)/(1+2S)$. The shifted discarded mass is at most $2e^{-41}/(1-e^{-13})$. The ideal row acceptance exceeds 0.96, and the ideal complete attempt accepts with probability greater than $0.96^{n_h}$.

The row total variation error (including rejection) is at most $13B/W$. Coupling the draws and conditioning on acceptance gives a total variation error at most $26 n_h B/(W\,0.96^{n_h})$. The lattice Gaussian moment bound $\mathbb E e^{a t_i}\le e^{a^2/(2D_i)}$ implies the omitted Gibbs mass is at most $2n_h e^{-41}$, since exclusion requires $|t_i|\ge6.5$. Therefore
\begin{equation}
 \delta_G\le \frac{26 n_h B}{W\,0.96^{n_h}}+2n_h e^{-41}.
\end{equation}
The outward-rounded maximum for the three geometries is $2.455\times10^{-12}$.

\subsection{Clock and transition probabilities}
For both Poisson laws the finite table uses rational Taylor enclosures for the exponential with 240-bit intermediate precision. The tail above 256 proposals is below $10^{-48}$ in each of the nine parameter settings, including the triangular mixture. Each retained weight is floored on the $W$ grid and residual mass is assigned to zero proposals. Total variation error of the clock is at most $257/W+10^{-48}$. Positive integer energy acceptance has absolute probability error less than $2/W$; index sampling uses multiply-and-reject to avoid modulo bias and the sign is a fair bit. Coupling each proposed step gives
\begin{equation}
 \delta_P\le(257+2\cdot256)/W+10^{-48}<6.671\times10^{-16}.
\end{equation}

\subsection{Readout, generator and contrast error}
Cap the circulation to the interval $[-T,T]$, writing $s_T=\mathrm{clip}(s,-T,T)$, $H_T=H(s_T)$, $F_T=F(s_T)$ with $T=20$. Bounds on these capped functions are $|H_T|<11014$, $|F_T|<3$. The discrete Gaussian moment bound for $s$ is $\langle e^{as}\rangle_\pi\le e^{2a^2}$, obtained by completing the square and using positivity of the dual Gaussian Fourier coefficients. Thus $\langle s^2\rangle\le4$, $\langle H^2\rangle<4$, and
\begin{align}
 \|s-s_T\|_2 &\le[2(T^2+8)e^{-T^2/8}]^{1/2},\\
 \|H-H_T\|_2 &\le[e^{2-(T-4)^2/8}/2]^{1/2},\\
 \|F-F_T\|_2 &\le6[2e^{-T^2/8}]^{1/2}.
\end{align}
For example $|H(s)|\le e^{|s|/2}/2$ and the moment bound controls the exponential-weighted tail; the bound for $F$ uses $|F|<3$. Markov contraction bounds the per-layout capping error by $\|f-f_T\|_2\|s\|_2+\|f_T\|_2\|s-s_T\|_2$. Summing the absolute four-layout coefficients (two) gives capping-error margins $b_H=8.669\times10^{-7}$ and $b_F=2.852\times10^{-9}$. These compare against the full circulation target.

The $V_0=2^{32}$ observable table is constructed with rational interval arithmetic; absolute error is at most $1/V_0$. Let $r_s$ be the sum of per-sign attempt rates of moves that change $s$ ($45/4$ for $\rho=1/4$, 15 for $\rho=4$). Since each move changes $s$ by at most 9, monotone $H_T,s_T$ have opposite-signed increments for paired signs. Consequently $M_H=11014r_s$, $M_s=9r_s$, $M_F=12r_s$ bound the absolute generator values. With $\epsilon_s=36 r_s/W+1/V_0$ and $\epsilon_f=2r_s(2/V_0+4\|f_T\|_\infty/W)+1/V_0$ bounding arithmetic errors, the integral contrast bias is at most
\begin{equation}
 u^2[2 M_fM_s(\delta_G+\delta_P)+\epsilon_f(M_s+\epsilon_s)+M_f\epsilon_s]+b_f .
\end{equation}
The midpoint distinct-pair joint law has TV error at most $\delta_G+2\delta_P$, giving bias
\begin{equation}
 4\|f_T\|_\infty T(\delta_G+2\delta_P)+2T/V_0+b_f .
\end{equation}
The rational certificate script rounds these bounds outward. Maximum margins for $H$ (before dividing by $Z$) and $F$, respectively, are $3.8347\times10^{-5}$ and $5.23\times10^{-7}$ for the integral estimator, $3.041\times10^{-6}$ and $1.3\times10^{-8}$ for the midpoint estimator. The largest rational center denominator has 86 bits; 30-bit stages and the bounded heights keep the center products within signed 128-bit arithmetic. Nonnegative squared and energy products use unsigned 128-bit arithmetic; the largest energy product is below $169Q_0^2<2^{128}$. Batch and generator sums fit the signed 128-bit accumulator under the above bounds. The independent 100-digit arithmetic check tests 106496 actual row weights; the maximum observed weight error is below 8 grid units, compared with the analytic bound of 132. Undefined-behavior sanitizer checks and runtime range assertions provide additional implementation checks.

\section{Complete finite-time results and statistical procedure}
There are nine parameter settings per estimator: three sizes and three rate/time protocols. Each parameter setting has 12 batches of 65536 independently sampled Gibbs configurations; use 16 (integral) or 32 (midpoint) trajectory branches per configuration. The complete design contains 216 batches and 14155776 independent equilibrium samples or midpoints. The distinct methods have disjoint seed lists. For each setting, the 12 batch means determine a Student-$t$ interval using 11 degrees of freedom with a two-sided Bonferroni family of 36 signed estimates ($t_*=4.239993368$). Add the analytic numerical-bias margin to each endpoint. The resulting simultaneous coverage is nominally 95\%, based on the batch-mean approximation. The sign and gain comparisons for the field-release preparation use its unnormalized numerator; the point estimates use the sampled normalization factor and the displayed intervals allow the true normalization factor to lie anywhere in $[1.601,1.649]$, using the deterministic bound above. For a positive gain magnitude the joint endpoints give the minimum amplified magnitude divided by the maximum baseline magnitude. The gain bounds follow from the same simultaneous intervals. All 36 direction signs are resolved by these intervals; all 12 matched-proposal gain comparisons have lower bounds above one. The same-time integral field-release gain at $L=4$ has lower bound 0.9821, and hence is inconclusive despite its larger point estimate.
\input{all_results.tex}
\input{gains.tex}
\section{Channel decomposition at the matched-proposal parameters}
For the Metropolis protocol with matched expected proposal counts, we resolve the contributions of accepted moves at $\rho=4$, $u=u_r$ and $\beta U=1$ on $L=4,6,8$. For every trajectory split the accepted signed circulation increments into four classes: all ordinary moves, the composite with the probe as its first plaquette, the composite with the probe as its second plaquette, and all other composite moves. These labels are carried into their reflected analogues in the reflected layouts. The sum is exactly $s(E_u)-s(E_0)$; this equality was asserted for every layout and trajectory. If $I_a^k$ denotes the increment sum in class $k$ under layout $a$, then
\begin{equation}
D_f=\sum_k\sum_a\sigma_a\mathbb E_\pi[f(s(E_0)) I_a^k].
\end{equation}
The common initial circulation cancels in the four-layout contrast because $\sum_a\sigma_a s(E_0)=0$. Global electric inversion changes the sign of each $I_a^k$, so only the odd part of the preparation density contributes to its expectation. This gives the same weights $H/Z$ and $F$ as in the primary estimators. The split into $|s(E_0)|\le5$ and $|s(E_0)|\ge6$ is invariant under inversion, making this identity valid for each group's contribution. The circulation threshold follows the channel calculation in Sec.~2 and was fixed before these batches. The main article groups the symmetrized conditional response by $r=|s-2|$.

The independent channel-resolved design comprises 36 batches, 12 per size, each with 16384 independent Gibbs starts and 16 paired four-layout trajectory branches per start. We use the integer Gibbs sampler of Sec.~4 and acceptance table, and generate each full-clock proposal count as the sum of two independent half-clock counts. The odd observable weights are capped at magnitude 20 and normalized by the sampled $Z$ for point estimates. The channel-resolved results below report point estimates and one independent-batch standard error; Sec.~5 gives simultaneous total-response intervals including the numerical-bias bounds of Sec.~4.
\begin{table}[htbp]\centering\small
\caption{Accepted-increment contributions in units of $10^{-3}$. Each value is mean $\pm$ one batch standard error. The centered composite changes sign between the two preparations at each tested size in these channel estimates.}\label{tab:channels}
\begin{tabular}{ccrrrr}\toprule
$L$ & Preparation & Ordinary & Center & Neighbor & Other\\\midrule
4&FR&$-1.761\pm0.289$&$-9.400\pm0.503$&$10.118\pm0.625$&$-2.198\pm0.210$\\
4&CL&$-0.792\pm0.223$&$5.243\pm0.439$&$1.643\pm0.396$&$-1.851\pm0.158$\\
6&FR&$-2.176\pm0.415$&$-11.728\pm0.930$&$11.776\pm0.700$&$-1.842\pm0.156$\\
6&CL&$-0.987\pm0.200$&$5.018\pm0.424$&$2.479\pm0.401$&$-2.042\pm0.058$\\
8&FR&$-2.273\pm0.330$&$-12.082\pm0.991$&$11.854\pm0.576$&$-2.315\pm0.087$\\
8&CL&$-1.311\pm0.289$&$5.351\pm0.626$&$2.839\pm0.443$&$-2.442\pm0.155$\\\bottomrule
\end{tabular}\end{table}
\begin{table}[htbp]\centering\small
\caption{Initial-circulation and total contrast contributions from the same channel calculation (units of $10^{-3}$). The point estimates sum to the total up to rounding. The two last columns report the unscaled residual means at the two source placements.}\label{tab:sectors_new}
\begin{tabular}{ccrrrrr}\toprule
$L$&Preparation&$|s|\le5$&$|s|\ge6$&Total& Left & Right\\\midrule
4&FR&$-0.023$&$-3.218$&$-3.241$&0.9264&0.9296\\
4&CL&$4.461$&$-0.219$&$4.243$&0.9465&0.9423\\
6&FR&$-0.308$&$-3.662$&$-3.970$&0.8653&0.8693\\
6&CL&$4.735$&$-0.268$&$4.468$&0.8847&0.8802\\
8&FR&$-0.864$&$-3.951$&$-4.815$&0.8379&0.8427\\
8&CL&$4.740$&$-0.303$&$4.437$&0.8567&0.8523\\\bottomrule
\end{tabular}\end{table}
The sum of every recorded channel and circulation group equals the terminal contrast within the precision of the calculation. The net signal is about $0.35$--$0.58\%$ of the right-layout residual circulation in these channel estimates. The competing contributions themselves can be several times larger. All channel-circulation-group values, standard errors and batch records are archived.

\section{Additional orientation and geometry controls}
The following floating-point controls use separate statistical designs; the fixed-point numerical-bias certificate in Sec.~4 applies to Secs.~3--5. The mixed-orientation design holds $\kappa_R+\kappa_L=1$, $\rho=4$, $\beta U=1$ and $u=0.5$. Each size-imbalance setting has 12 batches of 65536 Gibbs starts and 16 trajectory branches. Put $\alpha=\kappa_R-\kappa_L$. The sign comparisons use an approximate 95\% Bonferroni family of 12. Table~\ref{tab:mix} includes the two inconclusive field-release signs at $\alpha=0.25$. Amplitude intervals here use an estimated normalization factor. The $3:1$ orientation mixture ($\alpha=0.5$) resolves the reversal across all three sizes within these intervals.
\begin{table}[h]
\centering\small
\caption{Mixed-orientation contrasts in units of $10^{-3}$. Values in brackets are approximate simultaneous intervals from the separate mixed-orientation design.}\label{tab:mix}
\begin{tabular}{ccrr}\toprule
$L$ & $\alpha$ & Field release & Conditional loop \\\midrule
4 & 0.25 & $-0.529\ [-1.697,0.639]$ & $1.196\ [0.493,1.900]$\\
4 & 0.50 & $-2.159\ [-3.344,-0.974]$ & $2.298\ [1.641,2.956]$\\
6 & 0.25 & $-1.376\ [-2.255,-0.497]$ & $0.997\ [0.473,1.520]$\\
6 & 0.50 & $-1.816\ [-3.378,-0.254]$ & $2.437\ [1.499,3.375]$\\
8 & 0.25 & $-0.914\ [-2.887,1.059]$ & $0.976\ [0.280,1.671]$\\
8 & 0.50 & $-1.835\ [-3.319,-0.351]$ & $2.039\ [1.157,2.921]$\\\bottomrule
\end{tabular}
\end{table}

\subsection{Temperature control at baseline source rate}
A separate independent-batch design at $\rho=1/4$ varies $\beta U$ on $L=4$ and varies $L$ at $\beta U=1$. The field-release law uses $\exp(\beta U s/2)$ and the conditional-loop density replaces the exponential factor in the conditional-density formula of the main article by $\exp[\beta U(s-2)]$, preserving the exact matched-mean construction at each $\beta U$. Eight batches of 65536 Gibbs starts per setting produced the signed contrasts. The 44-test Student-$t$ Bonferroni family includes the two preparation contrasts at $u=0.1,0.25$ across 11 size--temperature settings: the eight $L=4$ temperatures below and $(L,\beta U)=(5,1),(6,1),(8,1)$. The amplitude intervals use the estimated normalization factor, and the sign decision uses the unnormalized numerator. The table gives all 11 settings at $u=0.25$. The estimates for the other primary observation time ($u=0.1$) and the secondary observation time ($u=0.5$) are in \texttt{evidence/temperature\_scan/}.
\begin{center}\begin{minipage}{\linewidth}\centering\small
\refstepcounter{table}\label{tab:tempsize}\textit{Table~\thetable: Temperature and size dependence at $u=0.25$.}\par\smallskip
\begin{tabular}{ccrrl}\toprule
$L$&$\beta U$&$10^3D_h$&$10^3D_c$&Opposite signs resolved?\\\midrule
4&0.20&$+0.039$&$+0.115$&Unresolved\\
4&0.35&$-0.051$&$+0.392$&Yes\\
4&0.50&$-0.173$&$+0.395$&Yes\\
4&0.75&$-0.206$&$+0.320$&Yes\\
4&1.00&$-0.271$&$+0.198$&Yes\\
4&1.25&$-0.232$&$+0.143$&Yes\\
4&1.50&$-0.135$&$+0.070$&Yes\\
4&2.00&$-0.036$&$+0.015$&Unresolved\\
5&1.00&$-0.267$&$+0.240$&Yes\\
6&1.00&$-0.300$&$+0.209$&Yes\\
8&1.00&$-0.332$&$+0.214$&Yes\\\bottomrule
\end{tabular}
\end{minipage}\end{center}

\subsection{Size dependence of the linear-response sign}
At $u=2$, an independent calculation on $L=4$ gives a positive interval for the linear-response difference, $[0.07644,0.20837]\times10^{-3}$. Separate calculations on $L=6,7,8$ resolve negative signs at the same time. The $L=5$ sign is unresolved.

\subsection{Local-window identity}
A useful geometric control is to retain only moves fully supported in a chosen block $B$ and leave the original Gibbs measure unchanged. With the height pinned outside $B$, write $z_B=Gh_B+b(e)$ for exterior heights $e$ and the principal Laplacian block $G$. Completing the square yields $H_E/U=z_B^TG^{-1}z_B/2+H_{\rm eff}(e)$. At fixed exterior the allowed circulations belong to the coset $b(e)+G\mathbb Z^{|B|}$. Conditional on the coset $r\in\mathbb Z^{|B|}/G\mathbb Z^{|B|}$, their Gibbs law is a discrete Gaussian independent of the exterior. A supported height move $k$ changes $z_B$ by $Gk$ and costs $z_B^Tk+k^TGk/2$. Hence two geometries with the same $G$ and same supported rates have the same conditional generator and conditional response kernel $K_B(r)$. Their restricted linear-response width difference is exactly
\begin{equation}
 X_B(4,L_y)-X_B(8,L_y)=\sum_r[p_{4,L_y}(r)-p_{8,L_y}(r)]K_B(r).
\end{equation}
For a three-plaquette axial block there are 56 cosets; for a centered $3\times3$ block there are 100352, with nontrivial Smith invariant factors $4,112,224$. In the separate window study ($L_y=4,6$, $\rho=1/4$, $u=2$), the average width difference grows from $0.635\times10^{-3}$ for the axial block to $1.101\times10^{-3}$ for the $3\times3$ block; the full value is $1.005\times10^{-3}$. The first increment has an approximate simultaneous interval $[0.166,0.767]\times10^{-3}$; extending to all three columns and restoring all other moves yields increments whose intervals include zero. The restricted response reproduces the order of magnitude of the width difference. Its exact coset decomposition isolates the conditional equilibrium weights for the restricted dynamics. The identity isolates the effect of local conditional Gibbs weights on the restricted width difference; the finite-size calculations quantify its contribution in the studied geometries.

\section{Reproduction}
The accompanying source and data archive contains the exact design, all 216 core batch records and the separate 36 diagnostic batches, integer probability tables, certificate and aggregation scripts, figure code and supporting control records. The Barker interval script and per-layout records are in \texttt{evidence/barker/}. Section~\ref{sec:mixthresholds} describes the separate $L=4$ acceptance-rule comparison. The accepted-jump clock and curvature, energy-pair contributions, route model and temperature criterion are documented in \texttt{evidence/clock\_control/}, \texttt{evidence/lattice\_channels/}, \texttt{evidence/network/} and \texttt{evidence/temperature/}. The two-temperature-crossing calculation and the nine-time lattice scan are documented in \texttt{evidence/double\_switch/}. The archive README gives the reproduction commands.
\section{Preparation thresholds for the two acceptance rules}\label{sec:mixthresholds}
Choose the conditional-loop preparation with probability $q$ and the field-release preparation otherwise. For a fixed size, observation time and proposal kernel, let $H_r=D_{h,r}$ and $C_r=D_{c,r}$ denote left-source minus right-source mean circulation under acceptance rule $r$. Conditioning on the preparation choice gives
\begin{equation}\label{eq:mixthreshold}
 D_r(q)=(1-q)H_r+qC_r,\qquad
 q_r^*=\frac{-H_r}{C_r-H_r}\quad(H_r<0<C_r).
\end{equation}
The affine identity holds at every size. Strict reversal between rules requires $D_M(q)D_B(q)<0$. When both rules have $H_r<0<C_r$, this holds precisely between their two thresholds. At either endpoint at least one rule gives equal responses. At $q=0.4$, the left source gives the larger response exactly when $C_r/|H_r|>3/2$ under the same endpoint condition. For other endpoint signs the product test applies directly. On the $L=2$ periodic square the two source locations coincide, so both contrasts vanish for every $q$.

\subsection{Fixed mixture and size comparison}
All entries in Table~\ref{tab:mixthresholds} use $\beta U=1$, $\rho=1/4$ and $u=1/2$. At each size both rules evolve the same initial distribution. At $L=3$ the intervals in Table~\ref{tab:barker} place $0.4$ between the thresholds. At $L=4$ the estimates of $(10^3H_r,10^3C_r)$ are $(-0.58785,0.48498)$ for Metropolis and $(-0.29322,0.39185)$ for Barker. The corresponding threshold estimates are $0.54794$ and $0.42801$. Thus $0.4$ is below both thresholds. At $q=0.5$ both rules favor the left source at $L=3$, whereas Metropolis favors the right and Barker favors the left at $L=4$. The deterministic thresholds certify reversal throughout $[0.37,0.43]$ at $L=3$; the nominal simultaneous 97.5\% threshold band resolves it throughout $[0.46,0.53]$ at $L=4$. 

\begin{table}[htbp]
\centering\small
\caption{Left-minus-right contrast at $q=0.4$ and threshold for each rule. The $L=3$ ranges are deterministic enclosures. For $L=4$ the contrast uses a nominal simultaneous $97.5\%$ interval for the fixed mixture, and the threshold uses a separate simultaneous $97.5\%$ band over all mixtures. Endpoints are rounded outwards.}\label{tab:mixthresholds}
\begin{tabular}{clrrr}\toprule
$L$ & Rule & $10^3\widehat D_r(0.4)$ & $10^3D_r(0.4)$ interval & $q_r^*$ interval\\\midrule
3 & Metropolis & --- & $[-0.0340,-0.0323]$ & $[0.4323,0.4340]$\\
3 & Barker     & --- & $[+0.0260,+0.0500]$ & $[0.3290,0.3638]$\\
4 & Metropolis & $-0.15872$ & $[-0.18845,-0.13862]$ & $[0.53060,0.57097]$\\
4 & Barker     & $-0.01919$ & $[-0.03628,-0.00698]$ & $[0.40937,0.45222]$\\\bottomrule
\end{tabular}
\end{table}

\subsection{Paired simulation and uncertainty at \texorpdfstring{$L=4$}{L=4}}
An initial integral-estimator run used 256 independent batches of 65,536 Gibbs starts with 16 trajectory branches per start. At $q=0.4$ its joint $97.5\%$ intervals for $10^3D_r$ were $[-0.21305,-0.13386]$ (Metropolis) and $[-0.04484,+0.00184]$ (Barker). The Barker sign was unresolved. An independent 1,024-batch run with disjoint seeds supplied 67,108,864 further starts. The rules share Gibbs starts, proposals and uniform acceptance draws within each run. Table~\ref{tab:mixthresholds} uses only the 1,024-batch run. Using $97.5\%$ at each of the two integral runs gives nominal coverage of at least $95\%$ across the initial and independent follow-up runs for the fixed-mixture family by the union bound. A separate midpoint calculation used 96 batches with 32 half-time trajectory branches per start. Its joint $97.5\%$ intervals were $[-0.22440,-0.09518]$ and $[-0.05577,+0.05122]$, respectively. The estimated Barker contrast at $q=0.4$ is $-1.919\times10^{-5}$; the 1,024-batch run resolves this sign.

For each rule let $\bar X$ and $S$ be the sample mean and sample covariance of the $n$ batch vectors $(N_{H,r},C_r)$, where $N_{H,r}=Z H_r$. For a candidate normalization factor $z$, set $v=((1-q)/z,q)^T$. The estimated contrast is $v^T\bar X$ with standard error $\sqrt{v^TSv/n}$. The additive integral-estimator bias margin is $v^Tb$ with $b=(8.872\times10^{-6},2.83\times10^{-7})^T$ on the unscaled components. The fixed-point kernel uses a rationally bounded Barker acceptance table on the same probability grid as Metropolis. The midpoint margins are $(9.5\times10^{-7},1.3\times10^{-8})^T$. Both calculations use the normalization bound $1.601\le Z\le1.649$ from Sec.~3.

For the fixed-mixture interval, add $c\sqrt{v^TSv/n}+v^Tb$ on each side of the estimate, taking $c=t_{n-1,1-\alpha/8}$ for two rules and two endpoints of $z$. Minimize the lower and maximize the upper bound across these endpoints. This encloses every allowed $z$ because the lower and upper bounds are respectively concave and convex in $1/z$. For the whole-mixture band use instead the projection of each rule's two-dimensional Hotelling region with radius
\[
 c=\sqrt{\frac{2(n-1)}{n-2}F_{2,n-2;\,1-\alpha/2}} .
\]
The two rules share the family level $1-\alpha$ by Bonferroni. For Table~\ref{tab:mixthresholds}, $n=1024$ and $\alpha=0.025$. Every line in the band from the 1,024-batch run is negative at $q=0$ and positive at $q=1$. The zero of the upper envelope bounds $q_r^*$ from below and the zero of the lower envelope bounds it from above. The statistical coverage uses independent-batch approximations with the deterministic numerical margins added. Raw batches, covariance calculations, numerical margins and seeds are in \texttt{evidence/acceptance\_thresholds/}.
\subsection{Matching accepted jumps and resolving the initial curvature at \texorpdfstring{$L=3$}{L=3}}\label{sec:matchedclock}
Let $\mathcal A_r$ be the equilibrium mean number of accepted jumps per unit $u$ for rule $r$, summing ordinary and composite moves. In equilibrium the expected count in time $u$ is $u\mathcal A_r$. The rate is the same for both source layouts: translating the extra ordinary source preserves the equilibrium expectation of its accepted rate, and the remaining proposals are common. For the parameters in Sec.~\ref{sec:mixthresholds}, the $L=3$ rates lie in
\[
 \mathcal A_M\in[2.25873441,2.25873445],\qquad
 \mathcal A_B\in[1.61066430,1.61066434].
\]
Keeping $u_B=1/2$ therefore gives a matched Metropolis observation time $u_M=u_B\mathcal A_B/\mathcal A_M\in[0.35654131,0.35654133]$. For Metropolis at this observation time the deterministic ranges for $10^3H_M$ and $10^3C_M$ are $[-0.337159,-0.326907]$ and $[0.370098,0.377471]$. At $q=0.4$ this yields
\[
 10^3D_M(0.4;u_M)\in[-0.054256,-0.045156],\qquad
 10^3D_B(0.4;1/2)\in[0.026066,0.049902].
\]
The two source orderings persist after matching the equilibrium mean accepted count. The factor $a_B(\xi)/a_M(\xi)=(1+e^{-|\xi|})^{-1}$ halves the rate at zero energy change and approaches one for large $|\xi|$. 

For the same Metropolis generator the quadratic coefficient in $D_f(u)=c_2[f]u^2+O(u^3)$ (Sec.~1) satisfies
\[
 c_2[f_h]\in[-0.00704581,-0.00702394],\qquad
 c_2[f_c]\in[0.00611202,0.00612505].
\]
Thus the pure field-release and conditional-loop preparations already order the source responses oppositely for sufficiently small positive observation time. Equation~\eqref{eq:mixthreshold} also gives a negative initial curvature coefficient at $q=0.4$ under Metropolis. The bounds concern the prepared responses; the linear-response autocorrelation in Sec.~2.2 has a different initial weight.

Both controls use the 689,023 configurations with $H_E/U\le32$. For finite-time propagation, paths are stopped on first exit and the nonnegative observable bounds of Sec.~2 enclose the full process. The calculation uses $u_M=0.3565413227$ and expands the contrast interval by $113$ times the maximum time uncertainty ($<5.96\times10^{-9}$). For the curvature, the two local generator actions include every allowed jump, including those leaving the retained set. The outer initial states and fixed-point arithmetic have separate bounds. For $f_h$ and $f_c$ respectively, the tail contributions to the error are at most $7.20\times10^{-6}$ and $2.78\times10^{-6}$, and the arithmetic error is below $3.74\times10^{-6}$ for either. These are deterministic enclosures for the full integer-field model. The calculation and its interval record are in \texttt{evidence/clock\_control/}.
\section{Ranking source locations using the elementary energy changes}\label{sec:energy}

\subsection{A sign test for a common coefficient in the two dynamics}
Let $\ell\in\{-,+\}$ index the two source placements. For symmetric proposals $h_\ell(x,y)$ and Gibbs energies $E(x)$, put $d_{xy}=\beta(E(y)-E(x))$. The two generators act on an observable $s$ by sums of $h_\ell(x,y)a_r(d_{xy})[s(y)-s(x)]$. Define $M_{\ell,\delta}$ by restricting the Metropolis sum to moves with $|d_{xy}|=\delta$. It is itself a generator, with the associated negative diagonal. The identity between the two acceptance functions gives
\[
 Q_{\ell,M}=\sum_\delta M_{\ell,\delta},\qquad Q_{\ell,B}=\sum_\delta w(\delta)M_{\ell,\delta},
 \qquad w(\delta)=(1+e^{-\delta})^{-1}.
\]
A finite network suffices for the argument. With initial distribution $\mu$ and common readout $s$, the signed order-$k$ term for a particular ordered sequence of energy magnitudes is
\begin{equation}
 T_{\delta_1\cdots \delta_k}=
 \frac{\mu\left(M_{-,\delta_1}\cdots M_{-,\delta_k}-
                   M_{+,\delta_1}\cdots M_{+,\delta_k}\right)s}{k!}.
 \label{eq:orderedenergy}
\end{equation}
Expansion of the matrix exponential now gives $c_{k,M}=\sum T$ and $c_{k,B}=\sum(\prod_i w(\delta_i))T$. The $T$ can have either sign because they include the diagonal exit-rate terms and the difference of layouts. All permutations of a given multiset of magnitudes have the same product weight. Summing these terms before separating signs cancels contributions with identical weights and gives the same criterion in the main text. If only one sign occurs, positive reweighting preserves it. If both occur, write $w_{\min},w_{\max}$ for the smallest and largest weights on the contributing moves. A necessary condition for a strict reversal of these coefficients is
\[
 (w_{\min}/w_{\max})^k<P/N<(w_{\max}/w_{\min})^k.
\]
Having more than one energy scale permits unequal weights. Whether they change the ranking also depends on which signed terms carry them. Multiplying both layout clocks for a given rule by the same positive factor multiplies its order-$k$ coefficient by that factor to power $k$.

For completeness, if the lower orders vanish and $Q_{\ell,r}$ are self-adjoint on $L^2(\pi)$, let $f=d\mu/d\pi$. The scalar exponential Taylor bound on the negative real axis and the spectral theorem give
\begin{equation}
 |D_r(t)-c_{k,r}t^k|\le
 \|f\|_{2,\pi}\|s\|_{2,\pi}
 \frac{t^{k+1}}{(k+1)!}
 \big(\|Q_{-,r}\|^{k+1}+\|Q_{+,r}\|^{k+1}\big).
 \label{eq:timeremainder}
\end{equation}
Thus the sign of a nonzero leading coefficient applies for a nonzero interval of positive observation times. Finite-time entries below use tighter propagation bounds. For the fixed-volume lattice, the total proposal rate and each single change in probe circulation are bounded. The initial densities and $s$ have finite second Gibbs moments at the temperature used here. The second-order sums may therefore be grouped by energy as above. Each term at a fixed starting configuration uses only finitely many moves.

\subsection{Two-step contributions on the \texorpdfstring{$3\times3$}{3 x 3} torus}
Reflection removes the constant and first-order contrast for the two pure preparations and their mixtures. Expanding the ordinary-source and composite generators in the sum $A_d C_R+C_R A_d$ gives the same two-step rate products as in Eq.~\eqref{eq:orderedenergy}, including the negative term evaluated at the departure state. Group each signed product by the smaller of its two energy magnitudes. The second energy is evaluated after the first update for the arrival term and at the original configuration for the compensating term. This convention retains the full generator product.

At energy cutoff 34, the intervals for the unbounded-field model for the zero crossing of the \emph{quadratic coefficient} as a function of preparation fraction are $[0.53476,0.53490]$ under Metropolis and $[0.51128,0.51148]$ under Barker. These use the same formula as in Sec.~9, with the two pure curvatures as endpoints. Choosing $q=0.52$ puts the mixture strictly between the two intervals. Table~\ref{tab:energybins} gives the rule-induced change. In a separate grouping by unordered absolute energy pair, let $T$ be the vector of summed Metropolis coefficients. Reflection cancels the ordinary-only contributions within each unordered energy pair, and terms with zero energy shift cancel pairwise between the arrival and compensating departure terms. The finite-cutoff vector $\widehat T$ is accumulated with integer rate-product weights on the same grid and normalized using rational Gibbs-weight bounds. At each state the sum of absolute coefficients before acceptance is at most $416/8=52$. Thus the $\ell^1$ error in $T$ is bounded by $2(52)/2^{32}$ for rate rounding, plus $2(52)$ times the omitted initial probability, plus a normalization error bounded by $2(52)(Z_{\mathrm{hi}}-Z_{\mathrm{lo}})/Z_{\mathrm{lo}}$ for each preparation, where the two normalization bounds bound the finite Gibbs sum. For the mixture $q=0.52$ at cutoff 34 the combined $\ell^1$ bound is below $8.534\times10^{-7}$. Positive and negative parts, and their weighted sums with $0<W\le1$, each change by at most this bound, with rational enclosures for the weights. Dividing the positive intervals yields $P/N\in[0.98441,0.98469]$ and $\bar W_-/\bar W_+\in[0.97522,0.97589]$. These enclosures are for the full integer-field coefficients. Repeating the calculation at cutoff 32 gives the wider intervals $[0.98389,0.98520]$ and $[0.97395,0.97717]$, respectively, which also satisfy the strict criterion. The script \texttt{equal\_weight\_groups.py} and its outputs in the lattice-channel archive reproduce the bounds. In units of $10^{-3}$, adding only the change from the unit-energy group to the original Metropolis coefficient gives a value in $[0.19734,0.20418]$. Removing this group's change from the complete Barker coefficient gives a value in $[-0.32257,-0.31573]$. The groups with minimum zero and one have negative net Metropolis contributions; the group with minimum two has a positive net contribution. The individual term change is $(W_{\boldsymbol\delta}-1)T_{\boldsymbol\delta}$, so the decrease of a negative contribution in magnitude raises the coefficient.

\begin{table}[htbp]\centering
\caption{Change in the quadratic response coefficient, $10^3(c_{2,B}-c_{2,M})$, at $L=3$, $\rho=1/4$, $\beta U=1$, and $q=0.52$. All intervals are rounded outwards. Each group and the total have separately bounded numerical and omitted-state errors.}\label{tab:energybins}
\begin{tabular}{lc}\toprule
Smaller absolute energy change in thermal units & Change in $10^3 c_2$\\\midrule
0 & $[+0.15470,+0.15812]$\\
1 & $[+0.39413,+0.39756]$\\
2 & $[-0.28447,-0.28104]$\\
3 or more & $[+0.00057,+0.00400]$\\
All terms & $[+0.27007,+0.27349]$\\\bottomrule
\end{tabular}
\end{table}

At $q=0.40$ the same calculation gives $10^3c_{2,M}\in[-1.77444,-1.77255]$ and $10^3c_{2,B}\in[-0.99208,-0.99018]$. Table~\ref{tab:mixthresholds} gives a positive Barker sign at $u=1/2$. Continuity therefore places at least one zero in $(0,1/2)$. At $q=0.52$ Metropolis instead crosses from negative at sufficiently short time to positive by $u=1/2$, since the latter time's Metropolis threshold is at most 0.4340. The calculations use the 866,467 states up to cutoff 34, with 689,023 states at cutoff 32 as a check. The archived scripts include the rational acceptance-product bounds, the initial mass bound for each preparation, and an independent finite-state generator check in \texttt{evidence/lattice\_channels/}.

\subsection{Barrier inequalities, time matching and a symmetry control}
For two simple routes of common length $n\ge4$, write $p_{r,L}$ and $p_{r,R}$ for the products of acceptances on the last three steps displayed in the main text. Every term in $(Q^j)_{ST}$ for $j<n$ vanishes by graph distance. At order $n$, the two possible sequences have neither diagonal generator factors nor return jumps. Enhancing either entrance by $\rho$ gives the occupancy contrast
\[
 D_r(t)=\frac{\rho\,a_r(0)^{n-3}}{n!}
             (p_{r,L}-p_{r,R})\,t^n + O(t^{n+1}).
\]
Set $P(a)=a^2/[(1+a^2)(1+a)^2]$. The right Barker product $b/[2(1+b)^2]$ decreases strictly for $b>1$. For $a>1$, $0<P(a)<1/8$, and the boundary above one is
\[
 b_c(a)=\frac{1-4P(a)+\sqrt{1-8P(a)}}{4P(a)} .
\]
The coefficients are strictly opposite on $b_c(a)<b<a^2$. At either boundary one rule's order-$n$ coefficient vanishes. The necessary subsequent order depends on the dynamics.

At $a=3$, $b=8$, $n=4$ and $\rho=1$, the coefficients of $t^4$ are $-1/1728$ and $+89/622080$ under Metropolis and Barker, respectively. In each rule the equilibrium accepted-jump rate is the same for both layouts because their two entrance edges have identical equilibrium conductances. The total rates are $692/401$ and $1912/2005$ per unit time for Metropolis and Barker. Thus a Barker observation time of $t_B$ matches the equilibrium mean count at Metropolis observation time $(478/865)t_B$. All response measurements start the particle at $S$.

\begin{table}[htbp]\centering
\caption{Eight-state target occupancy contrast multiplied by $10^5$. Columns compare the two rules at equal observation time and after matching the equilibrium mean accepted count.}\label{tab:networktime}
\begin{tabular}{cccc}\toprule
$t_B$ & Barker & Metropolis at $t_B$ & Metropolis at $(478/865)t_B$\\\midrule
1 & $[2.46540,2.46541]$ & $[-10.91653,-10.91652]$ & $[-2.07975,-2.07974]$\\
4 & $[-45.61618,-45.61616]$ & $[-67.91165,-67.91163]$ & $[-47.04613,-47.04611]$\\\bottomrule
\end{tabular}
\end{table}
For these intervals the program sums the uniformization expansion of both finite generators with rational arithmetic through order 82 and bounds the remaining Poisson tail geometrically. Dense matrix exponentiation provides a second calculation. A symmetry check assigns the same site energies to the two complete profiles: exchanging routes then interchanges the two generators while preserving $S$ and $T$, giving zero contrast at every observation time. The exact rates, enclosures, and the checks at route lengths 4, 5, 7 and 10 are in \texttt{evidence/network/}.

\subsection{Temperature criterion for a fixed pair of routes}\label{sec:fixedtemperature}
Consider two internally disjoint routes of the same length $n$ from $S$ to $T$, with no other edges. Every edge has the same symmetric base proposal rate, set to one. In each layout one entrance has proposal rate $1+\rho$ in both directions, with $\rho>0$. The particle starts at $S$, and $D_r(t)$ is the difference in the probability of being at $T$ at time $t$, with the left entrance enhanced minus the right. Keep all site energies fixed as the inverse temperature $\beta$ varies. For each route $\gamma$, let $d_i=E_{i+1}-E_i$ in the direction from $S$ to $T$, and define
\[
 \Delta=E_T-E_S=\sum_i d_i,\qquad
 V_\gamma=\sum_i|d_i|,\qquad S_\gamma=\sum_i d_i^2 .
\]
Both routes have the same $\Delta$. Write $\Pi_{r,\gamma}=\prod_{i=1}^{n}a_r(\beta d_i)$ for the product over \emph{all} steps. A walk reaching $T$ at order $n$ uses one whole route. Thus the difference of the two layouts at this order is
\begin{equation}\label{eq:fixedtemperaturecoefficient}
 D_r(t)=\frac{\rho}{n!}\big(\Pi_{r,L}-\Pi_{r,R}\big)t^n+O(t^{n+1}).
\end{equation}
The identities $\max(d,0)=(d+|d|)/2$ and $(1+e^x)^{-1}=e^{-x/2}/[2\cosh(x/2)]$ give the exact products
\[
 \Pi_{M,\gamma}=e^{-\beta(\Delta+V_\gamma)/2},\qquad
 \Pi_{B,\gamma}=2^{-n}e^{-\beta\Delta/2-C_\gamma(\beta)},\qquad
 C_\gamma(\beta)=\sum_i\log\cosh(\beta d_i/2).
\]
Metropolis favors the route with smaller $V_\gamma$ at sufficiently short times for every fixed $\beta>0$. Barker favors the one with smaller $C_\gamma(\beta)$ whenever these costs differ. For finitely many fixed increments, $\log\cosh x=x^2/2+O(x^4)$ at zero and $\log\cosh x=|x|+O(1)$ as $|x|$ grows. Hence $C_\gamma(\beta)=\beta^2 S_\gamma/8+O(\beta^4)$ at high temperature, and $C_\gamma(\beta)/\beta\to V_\gamma/2$ at low temperature. If $S_L<S_R$ and $V_L>V_R$, the leading Barker contrast is positive at sufficiently high temperature and negative at sufficiently low temperature, while the leading Metropolis contrast is negative throughout. Continuity then gives at least one positive $\beta$ with $C_L=C_R$. Exchanging route labels gives the reverse ordering. Equality of the relevant totals requires a separate comparison, and a zero of the order-$n$ coefficient leaves the next time order to decide the sign.

For the eight-state example, use the energy unit $E_0$ and inverse-temperature unit $E_0^{-1}$ of the main article. The fixed site energies from $S$ to $T$ are $(0,0,\log 9,\log 3,0)$ and $(0,0,\log 8,0,0)$. They give $V_L=4\log 3>2\log 8=V_R$ and $S_L=6(\log 3)^2<2(\log 8)^2=S_R$. To locate a change of sign, set $a=3^\beta$, $b=8^\beta$. Divide the two Barker products by their common zero-increment entrance factor $1/2$ and take their difference,
\[
 F(\beta)=\frac{a^2}{(1+a^2)(1+a)^2}-\frac{b}{2(1+b)^2}.
\]
At $\beta=5.857805211$, interval arithmetic gives $10^{16}F\in[1.0277,1.0278]$, and at $\beta=5.857805212$ it gives $10^{16}F\in[-1.9020,-1.9018]$. This brackets the unique positive zero of the short-time coefficient for these energies (Sec.~11). At high temperature with $S_L\ne S_R$, the leading Barker contrast coefficient scales as $\beta^2$. The range of observation times on which a strict coefficient predicts the ordering can depend on $\beta$ and on $n$; the remainder bound and the leading coefficient must be compared for the chosen observation time.

At observation time $t=1$ and $\rho=1$, exponentiating the full generators gives $(D_M,D_B)\simeq(-1.09165\times10^{-4},\,2.46540\times10^{-5})$ at $\beta=1$ and $(-1.30862\times10^{-8},\,-1.47583\times10^{-9})$ at $\beta=6$. At $\beta=5$ the same Barker contrast changes from $+2.5352\times10^{-12}$ at $t=0.1$ to $-1.0346\times10^{-9}$ at $t=1$. These signs can also be bounded by uniformization at rate 3. With $x=3t$, sum the exact rational target-probability differences for jump counts 0 through 48, weighted by $x^k/k!$. The absolute tail before multiplication by $e^{-x}$ is at most $x^{49}/[49!(1-x/50)]$ for the observation times reported here. This gives the same signs at each observation time. Thus a prescribed observation time can give a different source ordering from the one selected by the first nonzero coefficient. The script and output in \texttt{evidence/temperature/} reproduce the interval bracket and the finite-time values.

\section{Two temperature reversals and a lattice time crossing}
\subsection{The next coefficient for a two-route response}
For two internally disjoint paths of $n\ge2$ edges sharing only $S,T$, use a row generator $Q$ with off-diagonal rates equal to the symmetric proposal rate times the thermal acceptance probability. All base proposal rates are one. In each of two layouts the proposal rate of a different entrance edge is raised by $\rho>0$ in both directions. The contrast is the difference of the $(S,T)$ entries of the two exponentials. Write $\Pi_L,\Pi_R$ for the unenhanced forward Barker products and $l,r_0$ for the forward entrance acceptance probabilities; $b_i$ denotes the acceptance probability from $T$ back to the last vertex of path $i$.

The first nonzero possible matrix power is $n$. Only the two shortest paths contribute there, giving $n!c_n=\rho(\Pi_L-\Pi_R)$. Because the graph is bipartite, the $(S,T)$ element of $Q^{n+1}$ consists of a shortest path with one diagonal factor inserted. Each contribution is the forward rate product multiplied by minus the sum of the exit rates at all vertices on that path. For the left-enhanced layout the exit-rate sums on the left and right paths are $n+\rho+r_0+b_R$ and $n+(1+\rho)l+b_L$. The identity that the two Barker acceptance probabilities on an edge sum to one gives these expressions, including both endpoints. For the right-enhanced layout the corresponding sums are $n+(1+\rho)r_0+b_R$ on the left and $n+\rho+l+b_L$ on the right. Subtracting the two matrix-power entries, with a factor $1+\rho$ on the enhanced path, cancels the entrance probabilities and gives
\[
 (n+1)!c_{n+1}=-\rho[(n+1+\rho)(\Pi_L-\Pi_R)+\Pi_Lb_R-\Pi_Rb_L].
\]
At equality of the products this reduces to $\rho\Pi(b_L-b_R)$. Direct exact rational matrix powers check both coefficients for 108 pairs of complementary edge rates with $n=2,\ldots,10$ (fixed seed 42037).

\paragraph{Absorbing-target check.}
Making $T$ absorbing replaces target occupation by the cumulative probability of first arrival. The shortest-path product is unchanged. At the next order one removes the final diagonal term $-(b_L+b_R)$ on both paths. Hence the modified coefficient satisfies
\[
 (n+1)!\left(c_{n+1}^{\rm hit}-c_{n+1}\right)
 =\rho(b_L+b_R)(\Pi_L-\Pi_R).
\]
It vanishes as a correction at equal products. On the fixed landscape below, $\Pi_L-\Pi_R=O(\beta^2)$ at high temperature. The term linear in $\beta$ in the next time coefficient therefore survives absorption. The two observables share the leading slope of the small positive root. The full root count below is proved for occupation. The script \texttt{evidence/entrances/arrival.py} checks both coefficients for both observables on the same 108 input pairs.

\subsection{Proof of the two-crossing theorem}
Fix energies $L=(0,0,2x,x,0)$, $R=(0,0,y,0,0)$ with $x>0$ and $\sqrt3<y/x<2$, and fix $\rho>0$. Write $V_i=\sum_j |d_{j,i}|$, $S_i=\sum_j d_{j,i}^2$ for the absolute and squared increments. The endpoints are equal. The two layouts are reflection equivalent at $\beta=0$, and all powers below $n$ have zero target contrast. For Barker, joint analyticity of the matrix exponential implies that $D_B/(\beta t^n)$ extends analytically to a neighborhood of $(0,0)$. Expanding the two coefficients derived above, using $b_i=1/2+\beta d_{n,i}/4+O(\beta^3)$, gives
\[
 \frac{n!2^n D_B}{\rho\beta t^n}
 =\frac{S_R-S_L}{8}\beta+\frac{d_{n,L}-d_{n,R}}{4(n+1)}t+O((\beta+t)^2).
\]
For $n=4$ in the specified family, $S_R-S_L=2y^2-6x^2>0$ and $d_{4,L}-d_{4,R}=-x$. The implicit function theorem gives a unique positive root near the origin for small positive $t$, namely $\beta_{\rm small}(t)=2xt/[5(2y^2-6x^2)]+O(t^2)$. The sign is negative below the root and positive just above it. For Metropolis the same argument uses the analytic continuation of the rates from the positive $\beta$ side (each uphill factor is exponential and each downhill factor is one). The normalization $n!D_M/(\rho\beta t^n)$ has limit $(V_R-V_L)/2<0$ at the origin.

To count the other roots put $z=\beta x$ and $r=y/x$. Four times the difference of the two products of hyperbolic cosines is
\[
 G(z)=\cosh(2z)+2\cosh z-1-2\cosh(rz).
\]
The leading Barker contrast has the opposite sign to $G$. Its Taylor coefficients for $z^{2k}/(2k)!$ are $4^k+2-2r^{2k}$, $k\ge1$. Their signs are the signs of $h(k)-1$ with $h(k)=\tfrac12(4/r^2)^k+(1/r^2)^k$. This strictly convex function satisfies $h(1)<1$ and tends to infinity. The integer coefficient sequence, omitting zeros, changes sign once from negative to positive. If $K$ is the last index with a negative coefficient, $G(z)/z^{2K}$ is strictly increasing on $z>0$: all earlier negative terms have nonpositive powers, all later positive terms have positive powers, and at least one positive term has strictly positive derivative. The series and its derivative converge locally uniformly. The ratio is negative near zero and tends to positive infinity. Hence the unique positive zero is simple. By analyticity and the implicit function theorem exactly one zero of $D_B/t^4$ persists near it for sufficiently small $t$. Away from these two root neighborhoods on any bounded compact positive inverse-temperature interval the leading coefficient is strictly separated from zero and the convergence of $D_B/t^4$ is uniform. The same compact-interval argument applies to the strictly negative Metropolis coefficient.

To cover the unbounded low-temperature interval, the leading right product is asymptotic to $e^{-\beta y}/4$ for Barker and is $e^{-\beta y}$ for Metropolis; the left product is $O(e^{-2\beta x})$. Thus for either rule the leading contrast coefficient is bounded above by $-c e^{-\beta y}$ for all sufficiently large $\beta$, with $c>0$. In every matrix-power term connecting $S$ to $T$, the sequence of actual jumps crosses at least one peak, of height at least $y$. The product of off-diagonal acceptance probabilities is bounded by $e^{-\beta y}$. Replacing non-diagonal factors by their proposal rates and the diagonal magnitudes by total proposal rates bounds the absolute row sums by $2(2+\rho)$. Consequently $|(Q^k)_{ST}|\le[2(2+\rho)]^k e^{-\beta y}$ for both layouts. The exponential-series remainder in the contrast is uniformly $O(t^5e^{-\beta y})$ for small $t$, preserving the strictly negative sign throughout this tail. Combining the two neighborhoods, compact intervals and tail proves that there are exactly two positive inverse-temperature roots for Barker and none for Metropolis at each sufficiently small fixed positive observation time. Here the threshold $t_0=t_0(x,y,\rho)>0$ may depend on the landscape and the entrance enhancement.

\subsection{Finite-time enclosures}
For $x=\log3,y=\log8,\rho=1$ the two opposite-sign brackets at $t=1$ are
\[
\begin{gathered}
(0.345602634811,0.345602634812),\\
(4.906656678563,4.906656678564).
\end{gathered}
\] The first crosses from negative to positive; the second crosses from positive to negative. These brackets prove at least two sign changes at this observation time. For each layout uniformization at rate 3 uses $I+Q/3$ with nonnegative entries; acceptance rates, diagonal entries and each propagated vector are enclosed on a grid of $10^{-60}$. Logs and exponentials are enclosed with adjacent correctly rounded Decimal values at precision 90, and rational operations propagate the outward bounds. The Poisson sum uses orders 0 through 100; with $\mu=3t$ the unnormalized remainder is at most $\mu^{101}/[101!(1-\mu/102)]$. Multiplication by the bounded $e^{-\mu}$ gives target-probability intervals; subtracting intervals for the two layouts gives the contrast. Exact rational endpoints and the exact rational coefficient check are provided by \texttt{evidence/double\_switch/}\allowbreak\texttt{verify\_network.py} and \texttt{network\_results.json} in the same directory.

\clearpage
\subsection{A bounded time crossing on the three-by-three lattice}
Keep $\beta U=1$, $\rho=1/4$ and the preparation weight $q=2/5$ fixed. The calculation uses the cutoff-32 set of 689,023 configurations, the nonnegative lower uniformization kernel of Sec.~9.3, the initial-mass bound and bounds on terminal-observable capping already used there. Integer powers of the lower kernel are shared among nine time values, grouping contributions by energy and circulation before applying the appropriate Poisson weights. The same error budget bounds each reported time separately. Table~\ref{tab:timecross} gives the outward-rounded intervals for $10^5D$ at three observation times. The Barker endpoint signs establish at least one sign change in $(0.30,0.40)$ by continuity; both Metropolis endpoint signs are negative.
\begin{table}[H]\centering
\caption{Contrast enclosures for the full integer-field model at three observation times for $q=2/5$.}\label{tab:timecross}

\begin{tabular}{rcc}
\hline
$u$ & Metropolis & Barker\\\hline
0.30 & $[-5.103,-4.402]$ & $[-1.219,-0.489]$\\
0.35 & $[-5.347,-4.592]$ & $[-0.577,0.211]$\\
0.40 & $[-5.213,-4.397]$ & $[0.400,1.253]$\\\hline
\end{tabular}
\end{table}
Together with Sec.~10.2, these results establish a time-induced change of the Barker preference at $q=0.40$ and an acceptance-rule-induced reversal of the leading short-time ranking at $q=0.52$. The program and complete nine-time intervals are in \texttt{evidence/double\_switch/}\allowbreak\texttt{lattice\_time\_scan.py} and \texttt{lattice\_time\_results.json}.

\clearpage
\section{Choosing an entrance from passive measurements}\label{sec:branch}
\subsection{What stays fixed}

The passive data consist of the equilibrium weights and the holding-time law conditional on each state. Assume a reversible, continuous-time Markov chain with resolved states, no extra edges, and known units of time. Only accepted jumps count as departures. Write $W=401/72$ and index the eight edges by their starting vertex in the order $0,1,\ldots,7,0$. At the reference point the edge conductances in unnormalized weights are
\[
 g^*=(1/2,1/10,1/12,1/4,1/2,1/9,1/9,1/2).
\]
The holding rate is $\lambda_i=A_i/w_i$, where $A_i=g^*_{i-1}+g^*_i$. Any difference between two solutions of the adjacent-sum equations satisfies $\delta g_i=-\delta g_{i-1}$. On an odd ring this forces $\delta g_i=0$. On an even ring there is one free parameter. In this case its interval is $[l,h]=[-1/12,1/10]$. For each placement $e=0,7$, add $1/2$ to $g_e$, divide each incident conductance by the weight of the departing site to obtain its two rates, and set the diagonal to minus their sum. This defines $Q_e(z)$. The passive generator $Q(z)$ omits the increment. The average equilibrium jump rate is $2\sum_i g_i/W$ before boosting. Alternation leaves this sum fixed and either boost adds $1/W$. For each placement even the enhanced holding rates are independent of $z$. Return times, correlations and the ordered list of visited sites can carry additional information.

\subsection{A sign certificate over the entire interval}

Let $\Delta(t,z)=[\exp(tQ_0(z))-\exp(tQ_7(z))]_{04}$. Put $v=(z-l)/(h-l)$ and $P_e=I+Q_e/3$. Each matrix is affine in $v$ and stochastic at both endpoints, hence throughout. The polynomial
\[
 F_N(v)=\sum_{k=0}^N\frac{\mu^k}{k!}
 \left[P_0(v)^k-P_7(v)^k\right]_{04},\qquad \mu=3t,
\]
approximates $e^\mu\Delta(t,z)$. To form its coefficients write each row $\mathbf e_0^\top P_e^k$ in the basis $B_{kj}(v)=\binom{k}{j}v^j(1-v)^{k-j}$. The initial row is the unit row at 0. Its successors satisfy
\[
 r_{k+1,j}=\frac{k+1-j}{k+1}r_{k,j}P_e(l)
      +\frac{j}{k+1}r_{k,j-1}P_e(h),
\]
where the arguments $l,h$ denote the two endpoint matrices in $z$ and missing rows carry zero weight. The rows within range are probability vectors. Thus the difference at site 4 has coefficients in $[-1,1]$ and its derivative in $v$ has coefficients bounded by $2k$ in absolute value. The tail bounds for the value and derivative are
\[
 R_N=\frac{\mu^{N+1}}{(N+1)!}\left(1-\frac{\mu}{N+2}\right)^{-1},
 \qquad R'_N=2\mu R_{N-1},
\]
by summing a geometric majorant for the omitted terms. We take $N=80$ and $\mu=3,12$. The bounds on the value before multiplying by $e^{-\mu}$ are below $8\times10^{-83}$ and $5.3\times10^{-34}$, respectively.

The program uses integer arithmetic with a common denominator of 540 for the endpoint matrices. It elevates all terms to degree 80. Since the basis is nonnegative and sums to one, the smallest and largest coefficients bound the polynomial. At $t=1$ we bisect only intervals whose coefficient bounds enlarged by $R_N$ still contain zero. At depth 32 the only undecided intervals have indices $j=585308890$ and $2315647856$ in $[j2^{-32},(j+1)2^{-32}]$. Each has opposite strict signs at its endpoints. The derivative coefficients on a depth-$k$ interval are $80\cdot 2^k$ times successive coefficient differences. Including $R'_N$ gives a positive derivative throughout the first interval and a negative derivative throughout the second. Converting back to $z$ and rounding outwards gives
\[
\begin{split}
 -0.05834906165&<z_-<-0.05834906159,\\
  0.01551152647&<z_+< 0.01551152653 .
\end{split}
\]
The middle interval favors the left. At $t=4$ no subdivision is needed. The largest coefficient plus $R_N$ is less than $-0.0002$ times the upper bound $\sum_{k=0}^N\mu^k/k!+R_N$ on $e^\mu$. Hence the contrast is strictly below $-0.0002$ everywhere. Both statements concern conductances at fixed temperature. The two temperature brackets in Sec.~11 concern a different variable.

\subsection{Fixed departure counts and elapsed time}

At site $i$ record whether a departure uses the incident even-indexed edge $j=2\lfloor i/2\rfloor$. Its probability is $p_i(z)=(g^*_j+z)/A_i$. Start at 0 and observe until a predetermined number $n$ of departures from $i$. The strong Markov property at successive visits makes the count $K$ binomial with parameters $n,p_i(z)$. This argument also covers independent restarts. It does not condition on the number of departures completed by a fixed deadline.

Let $a_-,b_-$ and $a_+,b_+$ be the displayed lower and upper bounds on the two roots. Write $F_x(k)=\Pr_x(K\le k)$ and $G_x(k)=\Pr_x(K\ge k)$ at $z=x$. Use the following fixed-sample rule with $\eta=0.025$.
\begin{itemize}
\item Choose left if $G_{b_-}(K)\le\eta$ and $F_{a_+}(K)\le\eta$.
\item Choose right if $F_{a_-}(K)\le\eta$ or $G_{b_+}(K)\le\eta$.
\item Otherwise defer the choice.
\end{itemize}
When the left is preferable, each erroneous tail in the second line has probability at most $\eta$ by binomial monotonicity. When the right is preferable, one of the two requirements in the first line has probability at most $\eta$. Thus the unconditional error is at most $2\eta$. At a tie both interventions give the same occupation. For $i=2$, $n=370$ the four critical counts in ascending order are $37,65,180,219$. At $z=0$, the probabilities of left, right and deferral are approximately $0.9006512$, $7.90\times10^{-8}$ and $0.0993487$. At $z=0.0155$ the deferral probability is $0.95262$. The guarantee assumes known $A_i$, weights and topology. It applies at the prescribed sample size, with no repeated testing.

For each site we enumerated $n=1,\ldots,13000$ and retained the first count at which the probability of a correct left choice at the reference point $z=0$ reaches $0.90$. Table~\ref{tab:timing} compares this same design criterion at all sites. Let $H_i$ be the mean first arrival time at $i$ from 0 under $Q(0)$. It is the component at 0 of the solution of $-Q_{-i,-i}h=\mathbf 1$, with the target row and column omitted, and $H_0=0$. The first departure costs $S_i=H_i+w_i/A_i$ on average. Subsequent departures in one continuous trajectory are separated on average by $W/A_i$, since the stationary departure rate is $A_i/W$ and returns regenerate the process. The two expected durations are therefore
\[
 T_{\rm continuous}=S_i+(n-1)W/A_i,\qquad
 T_{\rm reset}=nS_i+(n-1)\delta ,
\]
where $\delta$ is the dead time to restart at 0. With instantaneous restarts the best site in this comparison changes from 2 to 0. When both sites use restarts, a reset cost of about $0.224$ time units makes their expected durations equal. This ordering concerns direction counts under the specified test at $z=0$. Neither timing information nor joint use of multiple detectors enters the test.

\begin{table}[!htb]\centering
\caption{Cost of choosing the better entrance at $t=1$. The observation times below refer to the passive calibration at $z=0$. Times are means in the units of the original symmetric proposals. Each independent restart begins at 0, with $\delta=0$.}\label{tab:timing}
\begin{tabular}{rrrrrr}
\toprule
Site & Departures & $\Pr_0(\mathrm{left})$ & $S_i$ & Continuous & Restarted\\
\midrule
0 & 10,919 & 0.90014 & 1.000 & 60,808.2 & 10,919.0\\
1 & 2,034 & 0.90036 & 8.109 & 18,879.2 & 16,494.6\\
2 & 370 & 0.90065 & 35.896 & 11,245.7 & 13,281.5\\
3 & 972 & 0.90188 & 42.833 & 16,266.6 & 41,634.0\\
4 & 5,385 & 0.90103 & 39.552 & 40,020.7 & 212,988.7\\
5 & 2,283 & 0.90042 & 38.711 & 20,836.0 & 88,378.0\\
6 & 539 & 0.90188 & 30.462 & 13,514.1 & 16,419.3\\
7 & 2,565 & 0.90032 & 7.441 & 23,374.8 & 19,087.1\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Equal numbers of starts, equal windows and one bit per trial}

Here the observer must choose between $z=0$ and $z=1/30$. These two alternatives have identical passive one-site summaries. Each trial begins at 0 and has length $t$, with fresh noise independent of earlier trials. The observer can leave the chain unchanged or add the channel at one entrance before each trial. The chosen rates stay fixed within that trial.

\paragraph{Direction at the start.}
On the passive chain the probability that the first exit occurs by $t$ and goes to 1 is
\[
 q_z(t)=(1/2+z)(1-e^{-t}).
\]
An exit to 7 or no exit contributes zero. At $t=1$ the probabilities are $0.31606028$ and $0.33713096$. For $N=6000$ trials choose the second alternative if the event occurs at least 1960 times. The two binomial error probabilities are $0.04008325$ and $0.04169804$ rounded up. The first alternative calls for boosting edge 0 and the second for boosting edge 7.

\paragraph{Target occupation.}
The probabilities of occupying 4 at time one under the same two alternatives are
\[
\begin{array}{lcc}
 \text{Layout} & z=0 & z=1/30\\ \hline
 \text{Passive} &0.000873966&0.000773678\\
 \text{Left} &0.001151096&0.000992969\\
 \text{Right}&0.001126442&0.001025539
\end{array}
\]
For probabilities $u,v$ in one row, define $h(u,v)=\sqrt{uv}+\sqrt{(1-u)(1-v)}$. All three affinities exceed $h_*=0.99999707$ using unrounded probabilities. A policy can randomize and choose the next layout conditional on the complete history. At any shared history the distribution of this choice is the same under the two hypotheses. Summing the square root of the product of the two conditional probabilities over choices and bits therefore gives at least $h_*$. Successive conditioning gives an affinity of at least $h_*^N$ between the joint laws of all recorded choices and outcomes. For laws $P,R$ with affinity $H$, Cauchy--Schwarz applied to $(\sqrt P-\sqrt R)(\sqrt P+\sqrt R)$ bounds their total variation by $\sqrt{1-H^2}$. The equal-prior probability of a wrong decision satisfies
\[
 P_{\rm err}\ \ge\ \tfrac12\big(1-\sqrt{1-h_*^{2N}}\big)>0.407
 \qquad (N=6000).
\]
The target bit samples a rare four-hop event. Its frequency changes little across these alternatives even when the entrance is chosen in response to earlier data. The directional bit needs a detector that resolves the first jump. Both protocols retain one bit of trajectory data per start.

\subsection{Stability to fixed errors in the passive rates}

Allow each passive conductance to vary independently within $1\pm\epsilon$ times its nominal value, with $\epsilon=10^{-3}$. Keep the weights and the added channel fixed. The two sets permit changes in escape rates. The observer knows the two sets and uses only the trial bits to discriminate them. This check concerns the preceding two-alternative experiment. The 370-departure test uses exact adjacent sums.

Let $B$ be the nominal passive generator and $M$ the nominal generator for a chosen layout, including the passive option. The actual generator lies entry by entry between $M-\epsilon|B|$ and $M+\epsilon|B|$, with entrywise absolute values. The matrices
\[
 P^\pm=I+(M\pm\epsilon|B|)/3
\]
are nonnegative. Their powers bound the powers of the actual stochastic matrix used in the exponential series. Summing through $k=48$ at $t=1$ gives lower and upper bounds after allowing for the upper tail, bounded before multiplication by $e^{-3}$ by
\[
 \frac{\gamma^{49}}{49!}\left(1-\frac{\gamma}{50}\right)^{-1},
 \qquad \gamma=3\max_i\sum_j P^+_{ij}.
\]
The left-minus-right contrast exceeds $1.38\times10^{-5}$ throughout the first set and is below $-2.30\times10^{-5}$ throughout the second. In each layout the smallest target probability in the first set exceeds the largest in the second. The smallest Bernoulli affinity is bounded from below by using the most separated endpoints, since $h(u,v)=\cos(\arcsin\sqrt u-\arcsin\sqrt v)$. This gives $h_*=0.99999669$ as a lower bound and hence $P_{\rm err}>0.401$ for every pair of chains from opposite sets with equal prior weights.

For passive rates $a$ towards 1 and $b$ towards 7 the first-bit probability is $\int_0^1 a e^{-(a+b)s}\,ds$. It increases with $a$ and decreases with $b$, as follows by coupling the two exponential clocks. Using the upper endpoint for $a$ and lower one for $b$ in the first set and the reverse in the second gives error bounds $0.04486$ and $0.04670$ with the unchanged threshold. The code uses rational series bounds for the exponentials, integer lower bounds on square roots and directed rounding for the binomial sums.

\subsection{Why the distance to the target sets the trial cost}

Consider two fixed candidate chains on a finite graph with a finite menu of layouts. Suppose they require opposite interventions for all sufficiently small $t>0$. The graph distance from the start to the probe is at least $d\ge 1$ for every layout, and some common layout has distinct order-$t^d$ occupation coefficients under the two chains. Suppose also that in some layout the rate of a specified first jump differs. For any fixed maximal error in $(0,1/2)$, the optimal number of starts grows as $\Theta(t^{-d})$ for target bits and $\Theta(t^{-1})$ for first-jump bits or full paths.

Indeed, a target success has probability at most $Ct^d$ uniformly over the finite menu by the generator expansion. After conditioning on the policy's random seed, both candidates assign probability at least $(1-Ct^d)^N$ to the all-zero history, which induces the same sequence of choices. Its overlap alone makes the mean error at least $(1-Ct^d)^N/2$. For full paths the history with no jumps gives the corresponding bound $e^{-N\Lambda t}/2$, with $\Lambda$ bounding the rates of leaving the start. Conversely, in the separating layout the probabilities are $O(t^d)$ with a gap at least $c t^d$. Comparing the empirical frequency to the midpoint gives an error of order at most $1/(Nt^d)$ by the variance bound. For the specified first jump the probability equals its rate times $t+O(t^2)$, giving the same argument with exponent one.

For the present example the coefficients of $t^4$ in the left-minus-right contrasts, computed from $(Q_e^4)_{04}/24$, are $89/622080$ and $-1183/23328000$. In the left layout the individual coefficients are $1049/311040$ and $1011647/349920000$. The passive rates towards 1 differ by $1/30$. This verifies all hypotheses. The asymptotic statement holds at fixed alternatives. The finite-window bound above is computed separately at $t=1$.

\paragraph{Reproduction.}
In \texttt{evidence/entrances/}, run \texttt{certificate.py} for the interval proof, \texttt{decision.py} for the departure counts and expected durations, and \texttt{trials.py} for the two-alternative comparison. The scripts print JSON. The script \texttt{temperature.py} plots the fixed-landscape temperature scan. The file \texttt{figure.py} reads \texttt{certificate.json} and writes the occupation curves and plotted values. The smooth curves use matrix exponentials evaluated at individual points. The interval proof covers the intervening values.

\clearpage
\endgroup

%% file: all_results.tex
\begin{table}[htbp]\centering\small\caption{Finite-time contrast estimates and nominal simultaneous 95\% intervals incorporating numerical-bias bounds, in units of $10^{-3}$. FR and CL denote field release and conditional loop. The same-time and matched-proposal controls are both retained.}\label{tab:all}\begin{tabular}{lccrrr}\toprule Method &$L$&$\rho$&$u$& FR & CL \\ \midrule
Integral & 4 & 0.25 & 0.500000 & $-0.587$ $[-0.932,-0.266]$ & $+0.530$ $[+0.334,+0.725]$ \\ 
Integral & 4 & 4 & 0.500000 & $-3.370$ $[-6.011,-0.888]$ & $+4.343$ $[+2.984,+5.703]$ \\ 
Integral & 4 & 4 & 0.421875 & $-3.344$ $[-4.486,-2.319]$ & $+3.774$ $[+3.204,+4.343]$ \\ 
Integral & 6 & 0.25 & 0.500000 & $-0.606$ $[-0.982,-0.257]$ & $+0.488$ $[+0.313,+0.663]$ \\ 
Integral & 6 & 4 & 0.500000 & $-3.378$ $[-4.604,-2.279]$ & $+4.825$ $[+3.981,+5.668]$ \\ 
Integral & 6 & 4 & 0.459239 & $-4.463$ $[-6.320,-2.782]$ & $+4.287$ $[+3.310,+5.264]$ \\ 
Integral & 8 & 0.25 & 0.500000 & $-0.716$ $[-1.028,-0.430]$ & $+0.463$ $[+0.267,+0.658]$ \\ 
Integral & 8 & 4 & 0.500000 & $-4.010$ $[-5.552,-2.611]$ & $+4.444$ $[+3.200,+5.688]$ \\ 
Integral & 8 & 4 & 0.475329 & $-4.596$ $[-6.429,-2.927]$ & $+4.279$ $[+3.660,+4.898]$ \\ 
Midpoint & 4 & 0.25 & 0.500000 & $-0.545$ $[-0.845,-0.268]$ & $+0.519$ $[+0.359,+0.680]$ \\ 
Midpoint & 4 & 4 & 0.500000 & $-3.682$ $[-4.958,-2.535]$ & $+4.452$ $[+3.913,+4.992]$ \\ 
Midpoint & 4 & 4 & 0.421875 & $-3.481$ $[-4.574,-2.514]$ & $+3.942$ $[+3.162,+4.722]$ \\ 
Midpoint & 6 & 0.25 & 0.500000 & $-0.623$ $[-0.963,-0.307]$ & $+0.488$ $[+0.330,+0.646]$ \\ 
Midpoint & 6 & 4 & 0.500000 & $-4.016$ $[-5.471,-2.705]$ & $+4.431$ $[+3.869,+4.993]$ \\ 
Midpoint & 6 & 4 & 0.459239 & $-4.154$ $[-5.133,-3.314]$ & $+4.114$ $[+3.618,+4.610]$ \\ 
Midpoint & 8 & 0.25 & 0.500000 & $-0.755$ $[-1.029,-0.507]$ & $+0.452$ $[+0.314,+0.590]$ \\ 
Midpoint & 8 & 4 & 0.500000 & $-3.783$ $[-4.941,-2.750]$ & $+4.627$ $[+4.037,+5.217]$ \\ 
Midpoint & 8 & 4 & 0.475329 & $-4.225$ $[-5.294,-3.306]$ & $+4.370$ $[+3.882,+4.858]$ \\ 
\bottomrule\end{tabular}\end{table}

%% file: gains.tex
\begin{table}[htbp]\centering\small\caption{Gain point estimates and simultaneous lower bounds (in parentheses), relative to the baseline at the same size.}\label{tab:gains}\begin{tabular}{lccrr}\toprule Method &$L$&$u$& Field release & Conditional loop \\ \midrule
Integral & 4 & 0.500000 & 5.743 (0.982) & 8.202 (4.120) \\ 
Integral & 4 & 0.421875 & 5.701 (2.565) & 7.126 (4.424) \\ 
Integral & 6 & 0.500000 & 5.579 (2.393) & 9.892 (6.013) \\ 
Integral & 6 & 0.459239 & 7.371 (2.920) & 8.790 (4.999) \\ 
Integral & 8 & 0.500000 & 5.600 (2.616) & 9.606 (4.865) \\ 
Integral & 8 & 0.475329 & 6.418 (2.934) & 9.249 (5.565) \\ 
Midpoint & 4 & 0.500000 & 6.751 (3.093) & 8.574 (5.758) \\ 
Midpoint & 4 & 0.421875 & 6.390 (3.068) & 7.591 (4.654) \\ 
Midpoint & 6 & 0.500000 & 6.452 (2.894) & 9.084 (5.994) \\ 
Midpoint & 6 & 0.459239 & 6.678 (3.545) & 8.433 (5.605) \\ 
Midpoint & 8 & 0.500000 & 5.009 (2.753) & 10.241 (6.851) \\ 
Midpoint & 8 & 0.475329 & 5.606 (3.310) & 9.672 (6.587) \\ 
\bottomrule\end{tabular}\end{table}

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{Wu2009} D. Wu, K. Ghosh, M. Inamdar, H. J. Lee, S. Fraser, K. Dill, and R. Phillips, Trajectory approach to two-state kinetics of single particles on sculpted energy landscapes, Phys. Rev. Lett. \href{https://doi.org/10.1103/PhysRevLett.103.050603}{\textbf{103}, 050603 (2009)}.
\bibitem{Dixit2014} P. D. Dixit and K. A. Dill, Inferring microscopic kinetic rates from stationary state distributions, J. Chem. Theory Comput. \href{https://doi.org/10.1021/ct5001389}{\textbf{10}, 3002--3005 (2014)}.
\bibitem{Metropolis1953} N. Metropolis, A. W. Rosenbluth, M. N. Rosenbluth, A. H. Teller, and E. Teller, Equation of state calculations by fast computing machines, J. Chem. Phys. \href{https://doi.org/10.1063/1.1699114}{\textbf{21}, 1087 (1953)}.
\bibitem{Barker1965} A. A. Barker, Monte Carlo calculations of the radial distribution functions for a proton-electron plasma, Aust. J. Phys. \href{https://doi.org/10.1071/PH650119}{\textbf{18}, 119 (1965)}.
\bibitem{Glauber1963} R. J. Glauber, Time-dependent statistics of the Ising model, J. Math. Phys. \href{https://doi.org/10.1063/1.1703954}{\textbf{4}, 294 (1963)}.
\bibitem{Peskun} P. H. Peskun, Optimum Monte-Carlo sampling using Markov chains, Biometrika \href{https://doi.org/10.1093/biomet/60.3.607}{\textbf{60}, 607 (1973)}.
\bibitem{Ritort} F. Ritort and P. Sollich, Glassy dynamics of kinetically constrained models, Adv. Phys. \href{https://doi.org/10.1080/0001873031000093582}{\textbf{52}, 219 (2003)}.
\bibitem{Garrahan} J. P. Garrahan and D. Chandler, Geometrical explanation and scaling of dynamical heterogeneities in glass forming systems, Phys. Rev. Lett. \href{https://doi.org/10.1103/PhysRevLett.89.035704}{\textbf{89}, 035704 (2002)}.
\bibitem{Lu} Z. Lu and O. Raz, Nonequilibrium thermodynamics of the Markovian Mpemba effect and its inverse, Proc. Natl. Acad. Sci. U.S.A. \href{https://doi.org/10.1073/pnas.1701264114}{\textbf{114}, 5083 (2017)}.
\bibitem{Klich} I. Klich, O. Raz, O. Hirschberg, and M. Vucelja, Mpemba index and anomalous relaxation, Phys. Rev. X \href{https://doi.org/10.1103/PhysRevX.9.021060}{\textbf{9}, 021060 (2019)}.
\bibitem{Kumar} A. Kumar and J. Bechhoefer, Exponentially faster cooling in a colloidal system, Nature \href{https://doi.org/10.1038/s41586-020-2560-x}{\textbf{584}, 64 (2020)}.
\bibitem{Ben} P. Ben-Abdallah, Mpemba effect in many-body systems near equilibrium, Phys. Rev. B \href{https://doi.org/10.1103/cthl-v65b}{\textbf{114}, 074306 (2026)}.
\bibitem{Teza} G. Teza, J. Bechhoefer, A. Lasanta, O. Raz, and M. Vucelja, Speedups in nonequilibrium thermal relaxation: Mpemba and related effects, Phys. Rep. \href{https://doi.org/10.1016/j.physrep.2025.10.009}{\textbf{1164}, 1 (2026)}.
\bibitem{Klich2026} I. Klich and M. Vucelja, Mpemba effect on near-complete graphs with independence Metropolis--Hastings dynamics, J. Phys. A: Math. Theor. \href{https://doi.org/10.1088/1751-8121/ae7228}{\textbf{59}, 255002 (2026)}.
\bibitem{Li2014} X. Li, A. B. Kolomeisky, and A. Valleriani, Stochastic kinetics on networks: When slow is fast, J. Phys. Chem. B \href{https://doi.org/10.1021/jp506668a}{\textbf{118}, 10419--10425 (2014)}.
\bibitem{Fitzgerald2023} S. P. Fitzgerald, A. Bailey Hass, G. D\'iaz Leines, and A. J. Archer, Stochastic transitions: Paths over higher energy barriers can dominate in the early stages, J. Chem. Phys. \href{https://doi.org/10.1063/5.0135880}{\textbf{158}, 124114 (2023)}.
\bibitem{Ahmad} G. Ahmad, S. Savel'ev, S. P. Fitzgerald, M. G. Mazza, and A. J. Archer, Nonequilibrium statistics of barrier crossings with competing pathways, J. Stat. Mech. \href{https://doi.org/10.1088/1742-5468/ae1211}{103206 (2025)}.
\bibitem{WangLu2026} Y. Wang and Z. Lu, Slow is fast: raising barriers to accelerate thermal relaxation, \href{https://arxiv.org/abs/2607.11877v1}{arXiv:2607.11877v1} (2026).
\bibitem{Lawley} S. D. Lawley, Extreme first-passage times for random walks on networks, Phys. Rev. E \href{https://doi.org/10.1103/PhysRevE.102.062118}{\textbf{102}, 062118 (2020)}.
\bibitem{Steinerberger} S. Steinerberger, Varadhan asymptotics for the heat kernel on finite graphs, \href{https://arxiv.org/abs/1801.02183v3}{arXiv:1801.02183v3} (2019).
\bibitem{Maggs} A. C. Maggs and V. Rossetto, Local simulation algorithms for Coulomb interactions, Phys. Rev. Lett. \href{https://doi.org/10.1103/PhysRevLett.88.196402}{\textbf{88}, 196402 (2002)}.
\bibitem{Gromov} A. Gromov, A. Lucas, and R. M. Nandkishore, Fracton hydrodynamics, Phys. Rev. Research \href{https://doi.org/10.1103/PhysRevResearch.2.033124}{\textbf{2}, 033124 (2020)}.
\bibitem{Khemani} V. Khemani, M. Hermele, and R. Nandkishore, Localization from Hilbert space shattering: From theory to physical realizations, Phys. Rev. B \href{https://doi.org/10.1103/PhysRevB.101.174204}{\textbf{101}, 174204 (2020)}.
\bibitem{Sala} P. Sala, J. Lehmann, T. Rakovszky, and F. Pollmann, Dynamics in systems with modulated symmetries, Phys. Rev. Lett. \href{https://doi.org/10.1103/PhysRevLett.129.170601}{\textbf{129}, 170601 (2022)}.
\bibitem{Li} Y. Li, P. Sala, F. Pollmann, S. Moudgalya, and O. Motrunich, Dynamics in the presence of local symmetry-breaking impurities, Phys. Rev. B \href{https://doi.org/10.1103/p1cm-9z8n}{\textbf{112}, 155108 (2025)}.
\bibitem{Hu} Y.-M. Hu and B. Lian, From the quantum breakdown model to the lattice gauge theory, AAPPS Bull. \href{https://doi.org/10.1007/s43673-024-00128-4}{\textbf{34}, 24 (2024)}.
\bibitem{HuHan} Y.-M. Hu, Z. Han, and B. Lian, Exponential U(1) symmetry-breaking phase as a disorder-free quantum glass, Phys. Rev. Lett. \href{https://doi.org/10.1103/ryb5-8ntp}{\textbf{137}, 096002 (2026)}.
\bibitem{Delfino} G. Delfino, C. Chamon, and Y. You, Topological order and fractons from gauging exponential symmetries, Phys. Rev. B \href{https://doi.org/10.1103/vvhq-wnll}{\textbf{113}, 045130 (2026)}.
\bibitem{Chandra} S. Chandrasekharan and U.-J. Wiese, Quantum link models: A discrete approach to gauge theories, Nucl. Phys. B \href{https://doi.org/10.1016/S0550-3213(97)80041-7}{\textbf{492}, 455 (1997)}.
\bibitem{DaiRing} H.-N. Dai, B. Yang, A. Reingruber, H. Sun, X.-F. Xu, Y.-A. Chen, Z.-S. Yuan, and J.-W. Pan, Four-body ring-exchange interactions and anyonic statistics within a minimal toric-code Hamiltonian, Nat. Phys. \href{https://doi.org/10.1038/nphys4243}{\textbf{13}, 1195 (2017)}.
\bibitem{ZhengLu2026} J. Zheng and Z. Lu, The memory hidden in response fluctuations: Trajectory-level fluctuation-response theory and inequalities for non-Markovian jump dynamics, \href{https://arxiv.org/abs/2608.20328v2}{arXiv:2608.20328v2} (2026).
\end{thebibliography}
